\documentclass[11pt]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,xcolor,fancyhdr}
\usepackage[unicode,breaklinks]{hyperref}
\definecolor{pine}{HTML}{075C5A}
\definecolor{ink}{HTML}{142E3B}
\definecolor{muted}{HTML}{486271}
\hypersetup{colorlinks=true,linkcolor=pine,citecolor=pine,urlcolor=pine,pdftitle={What a Collatz landing reveals about a short starting interval},pdfauthor={Rahil Banthia}}
\newtheorem{theorem}{Theorem}
\newtheorem*{criterion}{Width criterion}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\ind}{\mathbf 1}

\newcommand{\G}{\mathcal G}

\newcommand{\titleline}[1]{{\sffamily\color{pine}\small\bfseries #1}\par}
\begin{document}
\thispagestyle{plain}
\noindent\titleline{NUMBER THEORY \hfill RESEARCH DRAFT \quad 1 JANUARY 2027}
\vspace{6mm}
{\raggedright\color{ink}\fontsize{24}{28}\selectfont\bfseries
What a Collatz landing reveals\\about a short starting interval\par}
\vspace{4mm}
{\noindent\large Rahil Banthia\par}
\vspace{4mm}
\noindent{\color{pine}\rule{\linewidth}{1.1pt}}\par
\begingroup\small\noindent\textbf{Abstract.}
Choose an integer uniformly from an interval near $X$ of binary logarithmic width $\Delta$. Observe its first shortcut Collatz iterate at most $X^{.99}$. Among sets of landing integers of natural entrance probability at most $p$, what fraction of starts can one capture? For fixed $0<a<.01$ and $B>1/2$, uniformly for $X^{-.4}\le\Delta\le(\log_2 X)^{-B}$ and $X^{-a}\le p\le1$, the answer is
\[
             (1+o(1))\left[2\Phi\!\left(\frac{p}{2\Delta\sqrt V}\right)-1\right],
 \qquad V=\frac{.01\log_2 X}{4(1-\frac12\log_2 3)^3},
\]
where $\Phi$ is the standard normal distribution function. We characterize the range of this law by a spacing condition and give a correction down to zero budget. For Tao's two odd harmonic samples, the total variation distance between the landing laws is at least $1/(w(x)(\log_2 x)^{3/2})$ on a set of integer cutoffs of natural density one, for each $w(x)\to\infty$. This rules out a power saving in $x$. We verify the integer form of this bound in Lean by elementary counting. We also bound the frequency of smaller gaps. The exponent $-3/2$ at every sufficiently large cutoff is equivalent to irrationality exponent two for $\log_2 3$. OpenAI's theorem on rational approximation in the field of curve periods gives this irrationality exponent and hence also the width range $B>1/2$ above.
\par\endgroup
\vspace{2mm}
\section{Two ways a starting interval leaves a trace}
A shortcut step halves an even integer and takes an odd integer $n$ to $(3n+1)/2$. A path starting above $Y$ can enter $[1,Y]$ only by halving. Thus its first entrance $v$ lies in $(Y/2,Y]$. The question here is how much the location of $v$, with the time of arrival hidden, tells us about where the path began.

After $d$ steps with $k$ odd departures, at first entrance,
\begin{equation}\label{phase}
       \lg(v/Y)=\lg(n/Y)-d+k\lambda+O(d/Y),
   \qquad \lambda=\lg 3,\qquad \lg=\log_2.
\end{equation}
Each odd departure contributes at most $1/(3Y\ln 2)$ to the error. On the circle of logarithms modulo one, the unknown time $d$ disappears. Each possible $k$ rotates the starting interval by $k\lambda$. For sufficiently narrow intervals the images for central counts are disjoint. Widen the interval and the first overlaps occur at good rational approximations to $\lambda$.

The picture alone cannot bound what an observer could learn by inspecting the last digits of $v$. Our upper bound will allow \emph{every} subset of the landing integers. The main step is to count paths backwards from one common site before entry. This gives a uniform likelihood bound before any sites are grouped into an event.

\subsection{The experiment}
Write $T$ for the shortcut map and $F_Y(n)$ for its first site at most $Y$, allowing time zero and a separate symbol for failure. For $A\subset(Y/2,Y]\cap\Z$, set
\[
  \pi_Y(A)=\lim_{N\to\infty}\frac1N\#\{1\le n\le N:F_Y(n)\in A\}.
\]
Here $Y$ is fixed inside the limit. Existence is known \cite{Leen,Plasma}. This probability differs from counting the elements of $A$ in the landing octave. Put
\[
 t=\lg X,\quad H=.01t,\quad Y=X^{.99},\quad
 \gamma=1-\lambda/2,\quad b=\frac{H}{2\gamma},\quad V=\frac H{4\gamma^3}.
\]
An interval $I=[L,U)\subset[X,2X)$ has width $\Delta=\lg(U/L)$. Write $P_I$ for uniform probability on its integers, and abbreviate $P_I(F_Y\in A)$ to $P_I(A)$. Our statistic is
\begin{equation}\label{budget}
     M_I(p)=\max\{P_I(A):\pi_Y(A)\le p\}.
\end{equation}
This is the optimal probability of detecting the short source under a bound $p$ on false positives in the limiting experiment.

\begin{theorem}[Short sources]\label{thin}
Fix $0<a<.01$. Choose any finite $s>0$ for which $\|j\lambda\|\gg j^{-s}$ for positive integers $j$, with $\|\cdot\|$ distance to $\Z$. For fixed $B>s/2$, uniformly when
\[
       X^{-.4}\le\Delta\le t^{-B},\qquad X^{-a}\le p\le1,
\]
one has
\begin{equation}\label{gauss}
 \boxed{\displaystyle
 M_I(p)=(1+o(1))\,\G\left(\frac p{\Delta\sqrt V}\right),
 \qquad \G(u)=2\Phi(u/2)-1 .}
\end{equation}
A union of $O(\sqrt t\log t)$ intervals of landing heights suffices to attain this asymptotic.
\end{theorem}
Some finite $s$ exists by the lower bound for linear forms in logarithms \cite{Baker}. Below we explain why one can take \emph{every} $s>1$. This gives the full range $B>1/2$ in the abstract. Theorem~\ref{thin} includes $\Delta=X^{-\rho}$ with $0<\rho\le.4$, also covered without any irrationality measure by Section~\ref{sec:cap}. The constants $.99$ and $.4$ leave room to sample the first $\lfloor t/2\rfloor$ parities accurately.

If $p\ll\Delta\sqrt V$ with ratio tending to zero, the answer is asymptotic to $p/(\Delta\sqrt{2\pi V})$. If $p/(\Delta\sqrt V)\to\infty$ the answer tends to one. In particular at $p=X^{-a}$ and $\Delta=X^{-a}/(2\sqrt V)$ it tends to $2\Phi(1)-1$, about $0.683$. The cap in \eqref{budget} is essential in this transition.
\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{figures/power.pdf}
\caption{The limiting probability and the Gaussian mass it selects. The horizontal scale is a ratio of a probability budget to a total width. The graph draws formula \eqref{gauss}, with no fitted parameters.}\label{powerplot}
\end{figure}

\subsection{The arithmetic transition}
For a wider interval the probability enhancement need not be large. At what widths does it vanish uniformly? Fix $0<a<.01$, $B_0>0$, $t^{-B_0}\le w\le1$ and put $p_0=X^{-a}$. For the next statistic use \emph{physical} width $|I|\ge wX$ and restrict $p_0\le\pi_Y(A)\le3p_0$. Define
\[
   L^+=\sup_{I,A}\frac{P_I(A)}{\pi_Y(A)},\qquad
   \mathcal R=\sup_{I,A}\left|\frac{P_I(A)}{\pi_Y(A)}-1\right|.
\]
Set $\ell=-\lg(1-w/2)$, the least possible log width. Let $\Omega_H$ put masses $g_H(k)$ at $k\lambda\bmod 1$, where for every real $r>0$
\[
 V_r=\frac r{4\gamma^3},\qquad
 g_r(k)=\frac{1}{Z_r}\exp\!\left(-\frac{(k-r/(2\gamma))^2}{2V_r}\right),
 \qquad k\in\Z ,
\]
and $Z_r$ normalizes the sum. Put
\[
 U_*=\sup_{J\subset\T,\ |J|\ge\ell}\frac{\Omega_H(J)}{|J|},
 \qquad S=\min_{k\ge1}\max\{\ell k,\sqrt{t}\,\|k\lambda\|\}
\]
where $J$ runs over circular arcs, including the full circle.
\begin{theorem}[Critical widths]\label{crit}
Uniformly for these $w$,
\[
 L^+=(1+o(1))U_*,\qquad U_*\asymp 1+S^{-1}+(\ell\sqrt t)^{-1}.
\]
Along any sequence, $\mathcal R\to0$ precisely when $S\to\infty$, and $\mathcal R\to\infty$ precisely when $S\to0$. If $S\ge1$ then $\mathcal R\ll S^{-1}$. If $S\le C$ then $\mathcal R\asymp_C S^{-1}+(\ell\sqrt t)^{-1}$.
\end{theorem}

Write
\[
 \tau=\limsup_{k\to\infty}\frac{-\ln\|k\lambda\|}{\ln k},\quad
 \theta=\frac1{2\tau},\quad L_*=\liminf_{k\to\infty} k^\tau\|k\lambda\|.
\]
For $w=t^{-\beta}$ the error $\mathcal R$ tends to zero if $\beta<\theta$ and is unbounded on a subsequence if $\beta>\theta$. At equality its limsup is zero, finite and strictly positive, or infinite according as $L_*$ is infinite, finite and strictly positive, or zero.

\paragraph{Arithmetic input.}
OpenAI's curve-period theorem \cite{Periods} gives irrationality exponent two for every irrational real in the field of curve periods. See also \cite{Huang} for prime logarithms and \cite{MIT} for independent verification of the external Lean development. For $r=2,3$ the path $z=r^u$, $0\le u\le1$, on the smooth algebraic torus has algebraic endpoints. The line integral of $z^{-1}\,dz$ is $\ln r$. Thus the field contains $\lambda=\ln 3/\ln 2$, irrational by unique factorization. An exponent $s+1>2$ admits only finitely many denominators with error below $k^{-s-1}$, giving $\|k\lambda\|\gg_s k^{-s}$. Dirichlet's theorem gives the reverse exponent. Hence $\tau=1$ and $\theta=1/2$.

At $w=t^{-1/2}$ the error stays bounded away from zero. It is bounded above exactly when $\lambda$ has bounded partial quotients, a question the exponent does not settle. Section~\ref{sec:rates} gives, for \emph{every} fixed $\beta\ge0$,
\[
              L^+-1=t^{\beta-1/2+o(1)},\qquad
              \mathcal R=t^{\beta-1/2+o(1)}
              \quad(w=t^{-\beta}).
\]
The dependence on \cite{Periods} is confined to specializations using $\tau=1$.

\subsection{Context}
Tao \cite[Proposition 1.11]{Tao} compares odd first landings from two harmonic windows. A suggestion following (1.20) raises the possibility of a power saving in the cutoff. Section~\ref{sec:tao} rules that out for those windows. The proved upper bound and the almost-boundedness theorem are unaffected. Theorems~\ref{stripthm} and \ref{dense} give the elementary obstruction and its density-one strengthening, both checked in Lean. The upper bound of Theorem~\ref{packthm} uses only elementary rational approximation. Theorem~\ref{osc} gives a relative formula even when the leading contributions from the two windows nearly cancel. Corollary~\ref{extrema} determines the two extreme exponents directly from $\tau$.

In plain terms, suppose we try to tell which of Tao's two samples supplied an integer by looking only at its odd landing. The best possible probability of a correct guess, with equal prior probabilities, is $(1+D(x))/2$. Choose the first sample on the set where its mass exceeds the second. The excess over a coin toss decays only as a power of the logarithm of the cutoff. If the partial quotients of $\lg 3$ are unbounded, multiplying that excess by $(\lg x)^{3/2}$ yields values arbitrarily close to zero and arbitrarily large. If they are bounded, the rescaled advantage stays between two positive constants.

Leen \cite{Leen} obtains relative entrance estimates with an additive error smaller than any fixed inverse power of the logarithm. Such an error can exceed the entire budget in \eqref{budget}. Power upper bounds for small sets appear in \cite{Atoms}. Pooling short intervals, and obstructions from rotations, are studied in \cite{Pooling}. We use three ideas from the Plasma project \cite{Plasma}. Its moving-entrance note L16105 develops the tilted record and signed rows. Note L15591 obtains the spacing criterion for strict arrivals to a specified site. The manuscript's chapter on entrance rates uses harmonic powers. The related sparse-defect problem in L16104 is a different question. We use these ideas to treat unrestricted first landings and rare tests against their natural frequencies. Our focus is the optimal capture probability for a \emph{single} short interval, including the regime where one band contains much more reference mass than the budget. The observer may use the exact integer. These conclusions concern first passage, with no assumption or conclusion of universal convergence.

\section{Counting the possible pasts of one integer}\label{sec:rows}

\subsection{A tilted record}
We follow the tilted record construction of Plasma L16105 \cite{Plasma}, giving the details for our normalization. Let $J_d$ count odd departures before date $d$ and put $u_{dk}=d-\lambda k$. Fix $0<\sigma<\gamma$. Mark zero and each date when $u_{d,J_d}-\sigma d$ exceeds all previous values. A word of length $d$ and weight $k$ ends at a mark precisely when every nonempty suffix of length $j$ has fewer than $\rho j$ ones, with $\rho=(1-\sigma)/\lambda>1/2$. Call the word strict.

For each word the affine identity is
\[
 T^d n=2^{-u_{dk}}n+U,\qquad U=\sum_{j:\ {\rm letter\ at\ distance}\ j\ {\rm odd}}3^{k_j-1}2^{-j},
\]
where $j=1$ denotes the last letter and $k_j$ counts the ones in the suffix of length $j$. On a strict word and all its suffixes, $0\le U\le B_\sigma=1/(3(2^\sigma-1))$. Exactly one inverse start is possible at a sufficiently large integer $z$ if $U=z\bmod 3^k$, with powers of two inverted, and none otherwise. This follows by reversing zeros by doubling and ones by $z\mapsto (2z-1)/3$, testing integrality successively. Every previous site is at least $2^{\sigma j}(z-B_\sigma)>z$ for all large $z$.

Let $C_{dk}(z)$ be the number of strict words with this congruence, multiplied by $2^{-u_{dk}}$. Use only the congruence in defining $C$, also for small $z$. Set $C_{00}=1$ and take out-of-range terms to be zero. Define the signed rows
\[
  E_{dk}=C_{dk}-\tfrac12(C_{d-1,k}+C_{d-1,k-1}).
\]
\begin{lemma}\label{rows}
For each $N$,
\[
 \sum_{d,k}(1+d)^N\sup_z |E_{dk}(z)|<\infty .
\]
The sum $K(z)=\sum_{d,k}E_{dk}(z)$ is zero on multiples of three and is bounded above and away from zero on all other residues.
\end{lemma}
\begin{proof}
We spell out the adaptation of the strict-row argument in \cite{Plasma}. The arithmetic input is the following fixed-modulus case of its residue lemma T1. For $n$ uniform on any interval of at least $2^{2l}$ consecutive positive integers, restricting $n$ to any specified class modulo three changes the joint law of $(T^l n,J_l)$ by $O_P(l^{-P})$ in variation for every $P$. Appendix~\ref{sec:fixed} explains the reduction to Tao.

For $k\le\rho d+1$, lift $z$ to an arbitrarily large representative modulo $3^{k+1}$, preserving also the inverse start class modulo three. Give all candidates in $2^{u_{dk}}[z-B_\sigma,z]$ weight $2^{-u_{dk}}\le3\cdot2^{-\sigma d}$. Set $l=\lfloor\sigma d/10\rfloor$. Omit tests on suffixes longer than $d-l$. The remaining tests, endpoint and count are determined by $(T^l n,J_l)$. The input interval has bounded weighted length and at least $2^{2l}$ sites for large $d$. Three times the weight from a single class therefore differs from the unrestricted weight by $O_P(d^{-P})$.

An omitted failure at length $j>d-l$ forces at least $\rho v$ ones in the last $v=j-d+2l>l$ positions of the first $2l$ letters, on subtracting the bound for length $d-2l$. On any full block of $2^{2l}$ consecutive members of the class the bits are fair. Indeed every length-$m$ word corresponds to one class modulo $2^m$, since adding $2^i$ flips bit $i$ while fixing all earlier bits. The union of the binomial tails is exponentially small, and end blocks cost $O(2^{2l-u_{dk}})$. This restores the omitted tests, in the class and without restriction.

Prepend a zero to a strict word to get the exact even half. To prepend a one the preceding start must be $2\bmod 3$ and the weight is multiplied by $3/2$. The new full-length test costs exponentially little by the same failure argument, enlarging $B_\sigma$ by 2 if needed to include the extra offset $2^{-u_{dk}}/3$. The class comparison thus gives $E_{dk}=O_P(d^{-P})$ uniformly. Outside the indicated range all terms vanish. Increase $P$ and sum.

Telescoping gives $K(z)=\lim_d\sum_k C_{dk}(z)$ uniformly. At multiples of three only zeros are legal. Averaging over $z\bmod 3^d$ gives the probability that a fair word passes all reversed tests. This has positive limit. Force a sufficiently long initial run of zeros in reverse and sum the binomial tails for later tests. Uniform convergence and periodicity now give a whole class modulo $3^h$ on which $K$ is bounded below. From any unit $z$ reverse $j-1$ zeros and a one to reach $(2^jz-1)/3$ in that class. The order of $2\bmod 3^{h+1}$ is $2\cdot3^h$, by lifting $4-1$. Thus $j$ can be bounded in terms of $h$ and taken large enough for strictness. Concatenate strict words from there. The weights multiply by $3\cdot2^{-j}$, giving a uniform lower bound.
\end{proof}

\subsection{A partition before entrance}
Choose $0<\delta<\min(.005,.01-a)$, $0<\sigma<\delta$, and put $D=\lfloor t/2\rfloor$. Take the last mark \emph{strictly before} first entry and call its site $z$, with $h=\lg(z/Y)$. Retain paths with $0<h\le\delta t$ and both the time to the mark and the lag from it to entry at most $D$. A label is eligible if it lies in this band, enters by $D$ steps from there and has no strictly positive local score up to but excluding that entry, the score having been reset at $z$.

For an eligible $z$ the retained paths are precisely all strict arrivals at $z$ of length at most $D$ from the source. The sites before $z$ are larger, and after it the test is independent of the past. This explains why we use two separate deadlines. Every path entering by $D$ is retained. Indeed the site preceding entrance is at most $2Y$ and the multiplicative log drop from $z$ to that site is at most $\sigma D$, giving $h\le1+\sigma D$.

For later use allow also a reciprocal octave, with weights proportional to $1/n$ on $[X',2X')$, $X\le X'\le X^{1.001}$. The parity bijection and summation over intervals give a discrepancy $O(2^D/(X\Delta))$ for the first $D$ parities from a uniform source, and $O(2^D/X')$ for the reciprocal source. Nonentry by the deadline requires at least $(D-.011t-O(1))/\lambda$ odd departures, by \eqref{phase} applied while still above $Y$. The fair binomial tail costs $O(X^{-.015})$, since $(1-H_2(.978/\lambda))/2>.015$ for binary entropy $H_2$. A nonunit label requires an all-even prefix of length at least $(.01-\delta)t$. Its probability is $O(X^{-.01+\delta}+1/(X\Delta))$ by counting multiples. We discard it. All losses are $O(X^{-c})$ for some $c>a$ for every $\Delta\ge X^{-.4}$.

\section{Two comparisons of entrance probabilities}\label{sec:comparison}
Throughout this section fix $0<a<.01$, $0<\sigma<\delta<\min(.005,.01-a)$ and $D=\lfloor t/2\rfloor$. Assume $\Delta\ge X^{-.4}$ for uniform sources and set $\Delta=1$ for reciprocal octaves. We can take $a<c<.01-\delta$, with constants depending on the fixed parameters. For a uniform source set
\[
 W(u)=\frac{X2^u\ln 2}{|I|}\ind_{\{X2^u\in I\}},\qquad
 G_r(s)=\sum_{m\in\Z}g_r(m)W^\circ(s-\lambda m-H),
\]
where $W^\circ$ denotes periodization. Use half-open intervals. The density $W$ has integral one and supremum $O(1/\Delta)$. For the reciprocal octave use $W=\ind_{[0,1)}$ and replace $H$ by $\lg(X'/Y)$, so that $G_r=1$.

\begin{lemma}[Mass on each label]\label{transfer}
Set $A_z=K(z)/(z\gamma\ln2)$ on eligible units. For each fixed $N$ their retained probabilities satisfy
\begin{equation}\label{mass}
 m_I(z)=A_z\left[G_{H-h}(h)(1+O(t^{-1/3}))+O_N(t^{-N}/\Delta)\right]+e_z,
 \qquad \sum_z|e_z|\ll X^{-c}.
\end{equation}
For any $0\le f\le1$ invariant under $T$ above $Y$ with natural mean $d(f)$,
\begin{equation}\label{base}
   \sum_z A_z f(z)=d(f)(1+O(t^{-1/3}))+O(X^{-c}).
\end{equation}
The constants are uniform in $f$. In the reciprocal case put $\Delta=1$.
\end{lemma}
\begin{proof}
Ignore the bounded offset provisionally. The mass is
\[
 \frac{1}{z\ln2}\sum_{d\le D,k} C_{dk}(z) W(h+u_{dk}-H).
\]
For the uniform law each legal word gets exactly $1/|I|$ on the interior. At each date and count each endpoint moves across $O_\sigma(1)$ possible integer labels. Since $C_{dk}\ll1$ by the row lemma and binomial convolution, the total boundary cost is $O_\sigma(t^2/(Y\Delta))$. For harmonic weights there is also a relative $O_\sigma(1/Y)$ weight error. Replacing physical lengths by cardinalities and normalizing costs $O(1/(X\Delta))$ or $O(1/X')$.

For fair independent bits put $D_l=l-\lambda J_l$ and $Q(v)=\sum_{l\ge0}\E W(v+D_l-H)$. Expected visits to any unit interval are bounded uniformly, since a return after $l$ steps requires a fresh drop at most one and has exponentially small probability. Thus $Q\ll1/\Delta$. Expanding $C$ by the recurrence, the infinite sum inside the prefactor is
\[
                  \sum_{i,j} E_{ij}(z)Q(h+i-\lambda j).
\]
The expansion is absolutely convergent. Terms with $i>t^{1/32}$ cost $O_N(t^{-N}/\Delta)$, also in any restriction of the original sum. For smaller $i$, restoring dates $d>D$ costs exponentially little times $1/\Delta$, by a binomial tail since $\gamma/2>.011$.

In the remaining $Q$ put $m=J_l+j$, $r=H-h$. For each $m$ at most one $l$ contributes, with $l=r+\lambda m-i+O(1)$. When $|m-r/(2\gamma)|\le\sqrt t\ln t$, all the dates specified by the periodized weight are valid and Stirling gives
\begin{equation}\label{stir}
       2^{-l}\binom{l}{m-j}=\frac{g_r(m)}{\gamma}\,(1+O(t^{-1/3})).
\end{equation}
Indeed $l=r/\gamma+O(\sqrt t\ln t)$ and $2(m-j)-l=2\gamma(m-r/(2\gamma))+O(1+t^{1/32})$. The local prefactor is $\sqrt{2/(\pi l)}$, and $Z_r=\sqrt{2\pi V_r}(1+O(e^{-c' t}))$ by Poisson summation. Outside this range binomial and Gaussian tails cost $O_N(t^{-N}/\Delta)$, first summing to $l=Ct$ and then using exponential decay. The argument works for $-1\le h\le0$ too, where one may replace $g_{H-h}$ by $g_H$. It gives
\[
 Q(h+i-\lambda j)=\gamma^{-1}G_{H-h}(h)(1+O(t^{-1/3}))
                        +O_N(t^{-N}/\Delta).
\]
Summing with the signed $E$ proves \eqref{mass} since $\sum|E|$ is bounded and $K$ is bounded below on units.

For two reciprocal octaves at $X$ and $X^{1.001}$, the main label sum against $f$ is identical. Errors are relative $O(t^{-1/3})$ plus absolute $O(X^{-c})$. Chain the reciprocal averages on $[X_j,2X_j)$, taking $(X_j,Y_j)=(X^{1.001^j},Y^{1.001^j})$ with the \emph{original} $f$ fixed. The auxiliary cutoffs only increase, so all preceding values of $f$ agree with its value at the label. Both errors sum geometrically. Partial summation identifies the limiting harmonic average with $d(f)$. Comparison in both directions, or multiplying the factors $1+O((1.001^jt)^{-1/3})$, gives \eqref{base}.
\end{proof}

We also need a lower bound on the probability of specified intervals of landing heights. Write $s_v=\lg(v/Y)\in(-1,0]$, and
\[
       \psi(s)=\gamma^{-1}\PP(D_l>-s\text{ for all }l\ge1),\qquad -1<s\le0 .
\]
This is bounded, monotone and bounded away from zero on $(-1,0]$. A sufficiently long initial run of unit drops gives the last assertion by positive drift.
\begin{lemma}[Heights]\label{heights}
For an interval $J\subset(-1,0]$ one has
\begin{align}
 P_I(s_v\in J)&=(1+O(t^{-1/3}))\int_J\psi(s)G_H(s)\,ds
                 +O_N(|J|t^{-N}/\Delta)+O(X^{-c}),\label{real}\\
 \pi_Y(s_v\in J)&=(1+O(t^{-1/3}))\int_J\psi(s)\,ds+O(X^{-c}).\label{reference}
\end{align}
In particular $\int_{-1}^0\psi=1$. The statements allow arbitrary interval endpoints.
\end{lemma}
\begin{proof}
Condition on the parity word through $D$. In the walk with independent real starting log of density $W$, the crossing decisions and membership in $J$ are cut by $O(D)$ points of the starting log. Until the first disputed decision, the true heights differ by $O(D/Y)$. Counting on each word's residue class gives total error $O(t^2(Y^{-1}+2^D/X)/\Delta)$, by summing the lengths of the exceptional log neighborhoods and the end errors. Together with the deadline tail this is $O(X^{-c})$. The harmonic case follows by partial summation.

Reverse the $d$ fair letters preceding first entry. The walk density at $s$ equals
\[
 \sum_{d\ge1}\E\big[\ind_{\{D_l>-s,\ 1\le l\le d\}}W(s+D_d-H)\big].
\]
Keep just the first $\lfloor t^{1/32}\rfloor$ reversed tests. No shorter word contributes for large $t$. A later failed test at $l$ costs $O(e^{-c'l}/\Delta)$ summed over dates, by conditioning at $l$ and the visit bound. Apply the estimate for $Q$ following \eqref{stir} after the retained letters. Extending the survival probability to infinity costs every inverse power times $1/\Delta$. This proves \eqref{real}. Apply the reciprocal case and \eqref{base} with the entrance test for $J$ to get \eqref{reference}. Taking the whole interval under reciprocal sampling proves normalization.
\end{proof}

\section{The optimal probability at short widths}\label{sec:proof}
We prove Theorem~\ref{thin}. Put $u=p/(\Delta\sqrt V)$ and $\varphi(x)=e^{-x^2/2}/\sqrt{2\pi}$. To verify uniformity, take any sequence of admissible sources and budgets. Pass to a subsequence on which $u$ has a limit in $[0,\infty]$. A violation of the relative estimate by a fixed factor would persist on such a subsequence. We treat the three possible regimes separately.

\subsection{An upper bound for arbitrary integer tests}
Put $F=\Delta\sqrt V$, $r=H-h$ and $b_r=r/(2\gamma)$ at each eligible unit label $z$. Call $k$ a candidate if $|k-b_r|\le\sqrt t\ln t$ and $h-H-\lambda k\bmod 1$ lies in the log source arc padded at both ends by $C_\sigma/Y$. Only one candidate is possible. Indeed the spacing for differences of this size is $\gg(\sqrt t\ln t)^{-s}$, larger than the padded width for $B>s/2$. The offset bound for a strict word shows that any actual arrival with central count gives a candidate, since its phase displacement is $\lg(z/(z-U))=O_\sigma(1/Y)$. Counts outside this range need not be unique.

For the sole candidate put $R_z=\sqrt{H/r}\,\varphi((k-b_r)/\sqrt{V_r})$, and put $R_z=0$ when there is none. For the entire retained mass $m_z$ of the label, Lemma~\ref{transfer} gives
\begin{equation}\label{individual}
  m_z\le \frac{A_z}{F}(R_z+\eta_t)+e_z^+,\qquad
  \eta_t\downarrow0,\quad \sum_z e_z^+\ll X^{-c}.
\end{equation}
Indeed on the original support $\Delta W=1+O(\Delta)$, and the Gaussian tail and the row remainder together cost $O_N(\sqrt t\,t^{-N})$ inside the parentheses. Padding identifies the candidate only. We keep the endpoint error outside the likelihood and may decrease $m_z$ by $\min(m_z,e_z^+)$, charging the loss to the discarded mass. Below $m_z$ denotes this trimmed mass, so \eqref{individual} holds with no additive error.

When $u\to0$, \eqref{base} and \eqref{individual} give, for any admissible $A$,
\[
 P_I(A)\le (1+o(1))\frac{u\,\varphi(0)}{\sqrt{1-\delta/.01}}
                     +O(X^{-c})+O\left(\frac{X^{-c}}{\Delta\sqrt V}\right).
\]
Both absolute errors are $o(u)$ because $p\ge X^{-a}$. Take the limit first and then let $\delta$ decrease to zero. The peak bound used here covers every retained unit label after the explicitly charged endpoint errors. Removing a further set of probability merely $o(1)$ could destroy the estimate for exponentially small $u$.

For $u\to u_0\in(0,\infty)$ use a more precise selection argument. Under $P_I$ the lag from the last mark to the landing exceeds $t^{1/4}$ with probability $o(1)$. Apart from the deadline error, some stretch of $\lfloor t^{1/4}\rfloor-1$ bits starting at a candidate record would have nonpositive tilted score. The parity bijection through $D$, a union over start dates and a binomial tail suffice. Consequently $h=O(t^{1/4})$ with probability tending to one. Also, for the odd count $k$ at the last mark,
\begin{equation}\label{count}
                        \frac{k-b}{\sqrt V}\ \Rightarrow\ N(0,1).
\end{equation}
Here are details. Couple the bits through $D$ to fair bits and let $M_l=J_l-l/2$. At the entrance date $d$ we have $\gamma d-\lambda M_d=H+O(1)$. The maximal inequality for the centered walk gives $d=H/\gamma+O_P(\sqrt t)$. Applying it on both sides of $\lfloor H/\gamma\rfloor$ for $O(\sqrt t)$ letters gives $M_d=M_{\lfloor H/\gamma\rfloor}+o_P(\sqrt t)$. Thus $J_d-b=M_{\lfloor H/\gamma\rfloor}/\gamma+o_P(\sqrt t)$, and the lag changes the count by $o_P(\sqrt t)$. This proves \eqref{count} by the ordinary central limit theorem. No independence of the clock and terminal site is used.

For $\xi>0$, giving the observer the label can only improve the maximum. The elementary positive-part inequality gives
\begin{equation}\label{NP}
 P_I(A)\ \le\ O(X^{-c})+
 \frac{\xi}{\Delta\sqrt V}\big((1+o(1))p+O(X^{-c})\big)
 +\sum_z\left(m_z-\frac{\xi A_z}{\Delta\sqrt V}\right)_+ .
\end{equation}
Write $B_z=R_z+\eta_t$ with $\eta_t>0$. Since $m_z\le A_z B_z/F$, the last sum is at most
$\sum_z m_z(1-\xi/B_z)_+$. With probability tending to one the lag bound and tightness in \eqref{count} ensure that the actual count is central. Thus it is the unique candidate, and $B_z=\varphi((k-b)/\sqrt V)+o_P(1)$. The clipped test is bounded and continuous with value zero at zero. By \eqref{count} the limsup in \eqref{NP} is bounded by
\[
                  \xi u_0+\int_{\R}(\varphi(x)-\xi)_+\,dx .
\]
Choosing $\xi=\varphi(u_0/2)$ gives $\G(u_0)$. The case $u\to\infty$ needs only $P_I(A)\le1$.

\subsection{Attainment by intervals}
For each integer $m$ in $|m-b|\le R\sqrt V$, take the arc $J_m$ obtained by rotating the source log interval by $H+\lambda m$. Split at the circular boundary if needed. For fixed $R$ the arcs are disjoint for large $X$, since $\min_{1\le j\le2R\sqrt V}\|j\lambda\|\gg_R t^{-s/2}>\Delta$. Their costs satisfy
\begin{equation}\label{cost}
 \sum_{|m-b|\le R\sqrt V}\int_{J_m}\psi=(2R+o(1))\Delta\sqrt V.
\end{equation}
In fact the rotations of any block of consecutive integers of length tending to infinity equidistribute uniformly in the starting angle. Apply this to the periodic bounded-variation function $\psi$ of mean one and integrate over the source interval. On $J_m$, $G_H\ge(1-O(\Delta))g_H(m)/\Delta$. By partial summation the corresponding sum of the lower bounds for the probabilities tends to $\int_{-R}^R\varphi(x)\,dx$ by \eqref{real}. The remainder $O_N(|J|t^{-N}/\Delta)$ summed over these arcs is $o(1)$.

If $0<u_0<\infty$ take $2R<u_0$ and use \eqref{reference}. The total cost is at most $p$ for large $X$, since $\sqrt t X^{-c}=o(p)$. Let $2R$ increase to $u_0$. For $u\to\infty$ keep $R$ fixed while taking the limit, then let $R$ grow. This avoids summing errors over $u\sqrt V$ bands. In both cases we may restrict to $R\le\log t$ by a diagonal choice.

When $u\to0$, fix $R>0$ small. The arcs have much more reference mass than the budget. Use as many whole arcs as needed and cut the last one to obtain $\psi$-integral $(1-\varepsilon)p$, for fixed $0<\varepsilon<1$. This continuous choice corresponds to a set of integers by the landing test. By \eqref{reference} its cost is at most $p$, even when just a fraction of one arc is needed. Since $\psi$ is bounded below, the total length used is $O(p)$. Thus the summed errors in \eqref{real} are $O_N(pt^{-N}/\Delta+\sqrt t X^{-c})=o(u)$ for large $N$. Even on the last piece $J\subseteq J_m$ we have
\[
 \int_J\psi(s)G_H(s)\,ds
 \ \ge\ \frac{\varphi(R)-o(1)}{\Delta\sqrt V}\int_J\psi(s)\,ds .
\]
Both laws use the same weight, so we need no equidistribution on a partial arc. Summing gives probability at least $(1-\varepsilon)u(\varphi(R)-o(1))$. Let $R$ and $\varepsilon$ tend to zero. This proves \eqref{gauss} in all cases.
\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{figures/rotation.pdf}
\caption{The same 17 odd counts at two log widths, rotated by $\lg3$. Each row is a possible odd count, shown relative to a common origin. In the wider case counts 12 apart overlap. Darker ribbons denote larger illustrative Gaussian weights.}\label{rot}
\end{figure}

\paragraph{The formal reduction.}
The Lean theorem \texttt{capture\_upper} works with a finite list of labels and the actual integer entrance map, with any nonnegative costs on the landing sites. If the source atoms are bounded by the projected label masses plus $d_v$, and the projected costs by $c'\pi_Y(\{v\})+e_v$, it proves the bound
\[
 M_I(p)\le\sum_v d_v+q\left(c'p+\sum_v e_v\right)+\sum_z(m_z-q A_z)_+
 \quad(q\ge0)
\]
for $c'\ge0$ and nonnegative errors. Use $\lfloor Y\rfloor,\lceil L\rceil,N=\lceil U\rceil-\lceil L\rceil$ and costs extended by zero off the octave. Charge the discarded and trimmed atoms to $d_v$ and use $(R_z+\eta_t)/F$ for the likelihood envelope in Lean. Omit empty bands. The cost hypothesis follows from \eqref{base} by testing the positive support of the excess, as in Section~\ref{sec:typical}. Take $q=\xi/F$ in \eqref{NP} and use the envelope in \eqref{individual}. For the small-ratio case choose $q$ equal to its peak bound, and at saturation take $q=0$. The companion lower bound combines disjoint bands of certified cost. The theorem \texttt{capture\_limit} proves convergence relative to any positive target when these two sets of estimates hold with arbitrarily small relative slack. The row estimates, normal limit and band estimates establishing those hypotheses here are mathematical inputs outside Lean.

\subsection{Beyond the sampling deadline}
There is a useful extension at the saturated end. Fix $0<a<.01$ and $p=X^{-a}$. Suppose $\Delta\sqrt t=o(p)$ and
\[
      |I|\ge X^{.01/\gamma+\epsilon}
\]
for some fixed $\epsilon>0$. Then $M_I(p)\to1$. Indeed choose $D'=\lfloor(.01/\gamma+\epsilon')t\rfloor$ where $0<\epsilon'<\epsilon$ and $.01/\gamma+\epsilon'<1$. The parity error is $O(2^{D'}/|I|)=o(1)$ and the binomial law gives entry by $D'$ with probability tending to one. The argument for \eqref{count} gives tightness of the entrance count on the $\sqrt V$ scale. For bounded $R$ use the same central arcs enlarged by $O(t/Y)$ at both ends to cover the affine error. Their combined cost is $O_R(\sqrt t(\Delta+t/Y+X^{-c}))=o(p)$ by \eqref{reference}, which concerns only the reference law. Let $R\to\infty$. This includes intervals of length $X^{.049}$, since $.01/\gamma<.049$.

\subsection{Almost every source position}\label{sec:typical}

The limit in Theorem~\ref{thin} extends much further when the starting position may have a small exceptional set. The probability budget can now be much smaller than $X^{-.01}$. Fix $B>s/2$ as before and put $\kappa=.01/\gamma=0.0481\ldots$.

\begin{theorem}[Simultaneous widths and budgets]\label{typical}
For every fixed $0<\varepsilon<1-\kappa$ there are $b_*>0$ and sets $\mathcal E_X\subset[0,1]$ of length $O(X^{-b_*})$ with the following property. For
\[
 I=[X2^\alpha,X2^{\alpha+\Delta})\subset[X,2X),\qquad
 X^{-1+\kappa+\varepsilon}\le\Delta\le t^{-B},
 \qquad \Delta X^{-b_*}\le p\le1 ,
\]
formula \eqref{gauss} holds uniformly for $\alpha\notin\mathcal E_X$. Its upper bound holds for all $\alpha$. One exceptional set works for every allowed width and budget.
\end{theorem}

Thus for intervals of physical length $X^{.049}$, the entire transition where $p$ is comparable with $\Delta\sqrt V$ is visible outside a power-small set of starting positions. The exceptional measure is in the initial log coordinate, or equivalently up to constants in normalized physical length. No averaging of the cutoff $Y$ is needed.

\paragraph{A one-sided comparison with no error floor.}
The next observation is useful even for arbitrarily small reference probabilities. It removes the additive loss for upper bounds.

\begin{lemma}\label{domination}
For each sufficiently large fixed $X$, and every $A$ in the landing octave,
\[
              \sum_{z:\ F_Y(z)\in A} A_z\le \pi_Y(A),
\]
where the sum is over the eligible units of Section~\ref{sec:rows}. One may choose any fixed finite lag bound in defining eligibility and any finite subset of the resulting labels above the strict inversion threshold.
\end{lemma}
\begin{proof}
Allow \emph{all} strict inverse words to each such $z$, at arbitrarily large dates. The inverse starts over all these words and labels are disjoint. Each has that $z$ as its last mark before entry, and strictness precludes visiting $z$ earlier. The weight $1/n$ is at least $2^{-u_{dk}}/z$ since the offset is nonnegative.

Sample with harmonic weights on $[2^R,2^{2R})$ and let $R\to\infty$ with the labels fixed. At each date $d$ in
\[
           (1+\eta)R/\gamma\le d\le(2-\eta)R/\gamma
\]
the total row weight with $|u_{dk}-\gamma d|\le\eta R/2$ is $K(z)+o(1)$ uniformly in those dates. This follows by the row limit and the binomial convolution, truncating $E$ at $\sqrt R$ then applying the binomial tail. All these starts lie inside the sampling interval for large $R$, since $\lg(z-U)$ stays bounded. The total normalizing weight is $R\ln2+o(1)$. The entrance probability therefore has lower limit at least $(1-2\eta)\sum_z A_z$ on the selected labels. Now use partial summation and let $\eta$ decrease to zero.
\end{proof}

\paragraph{A discrepancy measure for the exceptional positions.}
Choose $\kappa<d_0<\kappa+\varepsilon$ with $d_0<.5$. Fix $\delta,\sigma$ as in Section~\ref{sec:rows}, for instance $.002$ and $.001$. Use $D'=\lfloor d_0 t\rfloor$ in the short-source partition. There is $c_0>0$ depending on $\varepsilon$ for which the rejection probability is $O(X^{-c_0})$ uniformly over all the new intervals. Indeed $2^{D'}/(X\Delta)\ll X^{-(\kappa+\varepsilon-d_0)}$, the mean drop at $D'$ exceeds $H$ by a linear margin, and nonunits cost $O(X^{-.01+\delta}+1/(X\Delta))$. The offset endpoint cost $O(t^2/(Y\Delta))$ is also power-small since $\kappa>.01$. Lemma~\ref{transfer}'s row estimate \eqref{mass} holds for this source with the same normalized remainder $O_N(t^{-N}/\Delta)$ and absolute losses $O(X^{-c_0})$, decreasing $c_0$ if necessary. In its proof the discarded dates above $D'$ still have a linear binomial margin for $H-h\le H$.

For arcs $J$ in the landing phase, including arcs crossing zero, there exist positive measures $\eta_X$ on the circle of total mass $O(X^{-c_0})$ such that
\begin{equation}\label{atyp}
 \pi_Y(J)\le(1+O(t^{-1/3}))\int_J\psi+
                \eta_X(J)+O(t^2 X^{-1+d_0}).
\end{equation}
To see this, keep the original comparison \eqref{base} at $D=\lfloor t/2\rfloor$ for the reciprocal full octave. By \eqref{mass} with $G=1$ and \eqref{base}, for every subset $A$ we have
$\pi_Y(A)\le (1+O(t^{-1/3}))P_{\rm rec}(A)+O(X^{-c_0})$.
Write $\nu=\nu_{\le D'}+\nu_{>D'}$ for the reciprocal law of finite landings pushed to the circle, split at the deadline. Choose $c_t=1+Ct^{-1/3}$ uniformly for all events and put
\[
       \eta_X=(\pi_Y-c_t\nu)_++c_t\nu_{>D'}.
\]
The positive part has power-small mass by testing its positive support. The second term has power-small mass by the deadline estimate. Thus $\pi_Y\le c_t\nu_{\le D'}+\eta_X$. For the remaining paths, the proof of \eqref{real} with $D'$ costs $O(t^2 X^{-1+d_0})$ per arc, including the log displacement since $d_0>.01$. For an upper bound extend the fair walk to all dates. Its density for $W=\ind_{[0,1)}$ is $\psi(1+O(t^{-1/3}))+O_N(t^{-N})$, whose last term is absorbed by positivity of $\psi$. This proves \eqref{atyp}.

For each $0\le m\le D'$ and each dyadic $r$ between $X^{-1+\kappa+\varepsilon}/2$ and 1, exclude the starting phases for which the closed arc starting at $\alpha+H+\lambda m$ of length $r$ has $\eta_X$-mass exceeding $rX^{-c_0/2}$. Its average mass over $\alpha$ is $r\eta_X(\T)$. Markov's inequality and the union bound give a single exceptional set of length $O(t^2 X^{-c_0/2})$. Rounding a width upwards to the next dyadic length now controls every whole arc $J_m$ and every piece $J$ of it since $\eta_X(J)\le\eta_X(J_m)$. Outside that set,
\begin{equation}\label{goodpiece}
        \pi_Y(J)\le(1+O(t^{-1/3}))\int_J\psi+O(\Delta X^{-c_1})
               \qquad(J\subseteq J_m\text{ an arc})
\end{equation}
for some $c_1>0$, because $d_0<\kappa+\varepsilon$.

\paragraph{Proof of Theorem~\ref{typical}.}
Choose $b_*$ smaller than $c_0/3$, $c_1/2$ and $(\kappa+\varepsilon-d_0)/2$, ensuring all polynomial factors in $t$ are harmless. In the upper bound of Section~\ref{sec:proof} use Lemma~\ref{domination} in place of \eqref{base}. The entire absolute loss $O(X^{-c_0})$ is now $o(p/(\Delta\sqrt V))$. For the small-ratio argument take $\delta$ arbitrarily small after fixing $d_0$, keeping $c_0$ uniform for $\delta\le.002$ (the only relevant exponent from nonunits is at least $.008$). Constants may depend on $\delta$. The count limit and the lag argument still hold with $D'$. This proves the upper bound for all starting positions.

For the lower bound use the central arcs of Section~\ref{sec:proof}. Their indices are less than $D'$ for large $X$. Equation \eqref{goodpiece} makes the summed additive cost $O_R(\sqrt t\,\Delta X^{-c_1})=o(p)$, even for the partially filled final arc. In \eqref{real} use $D'$ instead of $D$. The absolute loss per arc, apart from the term proportional to $|J|/\Delta$, is now $O(X^{-c_0})$ by the same parity, boundary and tail estimates. Its sum is $o(p/(\Delta\sqrt V))$ and $o(1)$. The other error sums exactly as in Section~\ref{sec:proof}. This proves the assertion.\hfill$\square$

\subsection{The entire curve, including events of zero density}\label{floorsec}

There is a second effect once $p$ is allowed to be arbitrarily small. For $n$ with first entrance divisible by three, \emph{every} earlier step must be even. Such landings cost nothing under $\pi_Y$. Write
\begin{equation}\label{exactfloor}
 e_I=P_I(3\mid F_Y)=
 \frac{\displaystyle\sum_{d\ge1}
 \#\big(I\cap(2^{d-1}Y,2^dY]\cap 3\cdot 2^d\Z\big)}
 {\#(I\cap\Z)} ,
\end{equation}
with the event false on failure. The sum has at most two relevant indices. At each one $2^d\asymp X/Y$, so $e_I\asymp X^{-.01}$ for $\Delta\ge X^{-.4}$. For fixed $Y$ the preimages of nonunits in this octave lie on finitely many halving rays and have density zero. Conversely every unit $v$ has $\pi_Y(\{v\})\gg 1/Y$, since $z=2v$ is eligible in Lemma~\ref{domination}. Hence a zero-cost event contains only nonunits. A path with a unit label stays in the units forever and cannot contribute to such an event. This proves $M_I(0)=e_I$ exactly for large $X$. In Lean, \texttt{nonunit\_lifts} proves the two directions of the halving description. Theorem \texttt{capture\_zero} assumes the stated support of the reference law on the octave.

\begin{theorem}[All budgets]\label{whole}
Fix $B>s/2$. Uniformly for $0\le p\le1$,
\begin{equation}\label{floorlaw}
       M_I(p)=(1+o(1))
          \left[e_I+\G\!\left(\frac p{\Delta\sqrt V}\right)\right]
\end{equation}
for every source with $X^{-.03}\le\Delta\le t^{-B}$. For $X^{-.4}\le\Delta\le t^{-B}$ the same assertion holds outside one set of initial log positions of length $O(X^{-b'})$ for some $b'>0$, simultaneously in $\Delta,p$. The upper bound holds everywhere in this larger range.
\end{theorem}
In particular, at very small budgets the extra probability due to the Gaussian is comparable to the free mass when $p$ has order $\Delta\sqrt V\,X^{-.01}$. Formula \eqref{floorlaw} is a relative estimate on the sum. When one term dominates it does not give an expansion to the order of the smaller term.

\begin{proof}
We first justify the upper bound. Use the deadline $D=\lfloor t/2\rfloor$ and $\Delta\ge X^{-.4}$. The total omission from missing the deadline and moving the endpoints is $o(X^{-.01})$. Keep the nonunit labels separate. Take $\sigma$ so small that $g_\sigma=1-H_2((1-\sigma)/\lambda)>\sigma$. For a nonunit label with lag $l$ the initial $d$ bits are all zero, and the site just before entry forces
\[
                 H-1-\sigma l\le d\le H+1 .
\]
The next $l-1$ letters have nonpositive score, so at least $\rho(l-1)$ are ones. On the paths entering by $D$ the parity coupling and the binomial entropy bound therefore show that nonunit labels with $l>L_0$ have mass
\[
       \ll X^{-.01}\sum_{l>L_0}2^{-(g_\sigma-\sigma)l}+o(X^{-.01}).
\]
Indeed sum $2^{-d}$ over the admissible prefixes first, then use the common coupling through $D$. For $l\le L_0$, each unit landing admits only $O_{L_0}(1)$ such starts, by enumerating the last $l$ letters and the possible $d$. An event of cost $p$ contains $O(Yp)$ units. The contribution to that event from these short lags and unit landings is at most
\[
                       O_{L_0}(X^{-.01}p/\Delta).
\]
Consequently when $u=p/(\Delta\sqrt V)=O(X^{-.01})$, nonunit labels contribute at most $e_I+o(X^{-.01})$, taking $L_0$ large after $X$. When $u/X^{-.01}\to\infty$ their entire $O(X^{-.01})$ mass is negligible. For unit labels the proof of Section~\ref{sec:proof} with Lemma~\ref{domination} applies at every budget. In \eqref{NP} and its small-ratio version the additive reference error is now zero. This proves the upper bound by subsequences.

For the matching lower bound we need upper bounds on the reference costs of very short arcs. First, uniformly for every interval $J$ in the landing octave in log coordinates,
\begin{equation}\label{costforty}
         \pi_Y(J)\le(1+O(t^{-1/3}))\int_J\psi+O(X^{-.041}).
\end{equation}
Here is the improvement over \eqref{reference}. Use reciprocal octaves on \emph{odd} starts for the comparison in \eqref{base} and replace $D$ by $\lfloor.95t\rfloor$. The nonunit labels disappear. The odd row is $C_{dk}-C_{d-1,k}/2$ for $d\ge1$, since a prepended zero is always legal and preserves strictness. Use a formal empty term one. The signed difference row is $E_{dk}-E_{d-1,k}/2$, of sum $K(z)/2$, and the odd reciprocal normalization doubles. Thus \eqref{mass} has the same main term $A_z$ with $G=1$. Take $\delta=.003$, $\sigma=.001$, so $1+\sigma D<\delta t$ eventually. The deadline and lattice-count errors are $O(X^{-.041})$ because
\[
         .95\,\big[1-H_2((.95-.011)/(.95\lambda))\big]>.042,
         \qquad 1-.95=.05.
\]
The first forced bit costs at most a factor two in the binomial bound. The endpoint count and the interval coupling cost $O(t^2(X^{-.05}+Y^{-1}))$. The reciprocal odd octave limit is the same natural mean, since an invariant-above-$Y$ test has the same asymptotic average on even starts by one halving, hence also on odd starts. Repeat the geometric comparison of Lemma~\ref{transfer}. In the proof of \eqref{real}, take the first forced step out before reversing the remaining fair steps. It translates the starting log by $\lambda-1$, leaving the periodized reciprocal density identically one. The limiting factor is still $\psi$. This proves \eqref{costforty}.

For $\Delta\ge X^{-.03}$ and $u$ at least a positive constant times $X^{-.01}$ we have $p\gg X^{-.04}\sqrt t$. Even after summing over $O_R(\sqrt t)$ arcs the error in \eqref{costforty} is $o(p)$. For smaller widths $\Delta\ge X^{-.4}$ we use \eqref{atyp} with $d_0=.2$. Repeat its dyadic argument down to radius $X^{-.42}$, instead of stopping at the least source width. For each central arc and every initial piece of length $r\le\Delta$, starting at its left endpoint on the circle, this gives outside a single power-small exceptional set
\[
       \pi_Y(J)\le(1+O(t^{-1/3}))\int_J\psi
                 +O\big(X^{-c_0/2}(r+X^{-.42})+t^2X^{-.8}\big).
\]
Use the same bound for an arc across the seam by working on the circle throughout. In filling the budget take whole arcs and then a piece starting at the left endpoint. Their lengths sum to $O(p)$ by positivity of $\psi$, and here $p\gg X^{-.41}\sqrt t$. The total extra cost is again $o(p)$.

Use the central-arc construction in Section~\ref{sec:proof} with a fixed slack in the cost. The absolute coupling errors in \eqref{real} are now $O(X^{-.015})$ per arc, directly from its proof at the half-bit deadline. After summation these are $o(X^{-.01})$. The errors proportional to the used length remain $o(u)$ when $u\to0$. Before filling the budget, discard any central arc whose closure meets that of $J_0$. At most one does, since the central spacings exceed $2\Delta$. This costs $O(\Delta)=o(\Delta\sqrt V)$ in the fixed-block model and $O(1/\sqrt t)$ in its lower sum. Even for $u\to0$ the remaining block still has more than enough cost to fill the budget. Now add the nonunits outside the chosen arcs for free. They contribute exactly $e_I$ in addition, since every all-even path lands in $J_0$. If $u=o(X^{-.01})$ take only the nonunits. This proves \eqref{floorlaw}.
\end{proof}

\subsection{Exactly which widths give the Gaussian law?}\label{sec:cap}
Testing the widest interval at a single budget turns out to settle the entire range. This criterion uses no irrationality measure.

\begin{criterion}
Let $0<a<.01$, $p_0=X^{-a}$, $X^{-.4}\le w=w(X)\le1$, and $d_C(t)=\min_{1\le j\le C\sqrt t}\|j\lambda\|$. Fix \emph{any} sequence of source intervals $I_X$ of exact width $w$. Then the following three assertions are equivalent.

\begin{enumerate}
\item[(i)] For every fixed $C>0$, $\sqrt t(w-d_C(t))_+=o(p_0)$.
\item[(ii)] The relative Gaussian law \eqref{gauss} holds uniformly for $X^{-.4}\le\Delta\le w$, every source location, and $p_0\le p\le1$, with the same interval construction.
\item[(iii)] $M_{I_X}(p_0)\le(1+o(1))\mathcal G(p_0/(w\sqrt V))$.
\end{enumerate}
\end{criterion}
In particular the upper bound at the smallest budget for one source of width $w$ forces the whole curve for every shorter source in range. The equivalence holds along arbitrary subsequences.

\begin{proof}
First assume (i).

Write $d=d_{2K}(t)$, where $K=K(t)\to\infty$ increases so slowly that $K\le\ln t$ and $\sqrt t(w-d)_+=o(p_0)$. This is immediate by diagonal choice. The elementary separation $d\gg3^{-2K\sqrt t}=X^{-o(1)}$ follows from $|3^j-2^l|\ge1$ for the nearest integer $l$ to $j\lambda$. Dirichlet gives $d\ll1/(K\sqrt t)$, hence $w\sqrt t=o(1)$.

Replace the log width $\Delta$ by
\[
       \Delta'=\min(\Delta,d-X^{-1/2})
\]
at the same left endpoint. This is still at least $X^{-.4}$. When any trimming occurs both widths are $\ge d-X^{-1/2}=X^{-o(1)}$, so $\Delta'/\Delta\to1$. Uniform integer sampling on these nested intervals changes total variation by
\[
 O\big((\Delta-\Delta'+X^{-1})/\Delta\big)
   =o\big(p_0/(\Delta\sqrt V)\big).
\]
The reference cost at fixed $Y$ is unchanged. Thus every test and the optimum differ by at most this error. When trimming occurs $p_0/(\Delta\sqrt V)\to0$, so the error is $o(\mathcal G(p/(\Delta\sqrt V)))$ uniformly for $p\ge p_0$. The target ratio changes by $1+o(1)$ uniformly by monotonicity, concavity and $\mathcal G(0)=0$. The achieving intervals from the narrowed source work for the original one as well.

Use the proof of Theorem~\ref{thin} on the narrowed source with candidate window $|k-b_r|\le K\sqrt t$. The padded width $\Delta'+2C_\sigma/Y$ is strictly below $d$, including both endpoint conventions. Every block of counts of diameter at most $2K\sqrt t$ consequently has at most one term supported at a given phase. Partition the two tails outside this candidate window into half-open blocks of length $K\sqrt t$. Uniformly in labels, after multiplying by $\Delta'\sqrt V$, their total contribution to the Gaussian part of the label estimate is $O(\sum_{l\ge1}e^{-c l^2K^2})=o(1)$, since $H-h\asymp t$. This estimate is needed instead of summing the absolute Gaussian tail and multiplying by $\sqrt t$, which would fail for arbitrarily slow $K$. The $O_N(t^{-N}/\Delta')$ row error contributes $O_N(t^{1/2-N})$ as before. No change to Stirling's cutoff in Lemma~\ref{transfer} is needed. Tightness and the lag argument still imply the true count is in the candidate window with probability tending to one. Every fixed central block in the lower construction is eventually disjoint, and a growing block is used only diagonally. This proves sufficiency.

The implication (ii) to (iii) is immediate. To prove that (iii) implies (i), argue by contradiction.

Suppose along a subsequence $w\ge d_C+\delta p_0/\sqrt t$ for fixed $C,\delta>0$. Use the original source of width $w$ at its given location. Put $F=w\sqrt V$. Since $d_C\gg3^{-C\sqrt t}$, $w/p_0\to\infty$ and $p_0/F\to0$. The target is $(\varphi(0)+o(1))p_0/F$.

If $F\to\infty$, partition the octave into $O(1/p_0)$ intervals each having $\psi$-integral at most $p_0/2$. Their true costs are at most $p_0$ by Lemma~\ref{heights}. The total source probability in the octave tends to one by the deadline bound, so some interval captures $\gg p_0$, contradicting the proposed upper bound. Otherwise pass to a further subsequence with $F$ bounded, so $w\to0$.

Choose $1\le j\le C\sqrt t$ minimizing $\|j\lambda\|$. For every $|m-b|\le r\sqrt t$ the arcs $J_m,J_{m+j}$ overlap on an arc $B_m$ of length at least $\delta p_0/\sqrt t$. The integer count $m+j$ is within a fixed multiple of $\sqrt V$ of $b$, so for $0<r\le1$ its individual contribution to $FG_H$ on $B_m$ is at least a constant $c_C>0$, independent of $r,X$ for large $X$. Choose $r>0$ small enough that the primary term on each $J_m$ is at least $\varphi(0)-\min(c_C/2,\varphi(0)/4)$. These estimates follow from $\sqrt V g_H(m)=(1+o(1))\varphi((m-b)/\sqrt V)$ and $wW=1+O(w)$ on the support.

Set $N(s)=\sum_m\ind_{B_m}(s)$, $B=\{N>0\}$, $d\mu=\psi(s)\,ds$. On $B$ one has
\[
        FG_H(s)\ge\varphi(0)+c N(s)
\]
for some $c>0$. For $N=1$ use the second contributing arc. For $N\ge2$ use only the $N$ distinct primary terms, each at least $3\varphi(0)/4$. In particular no repeated secondary terms are counted twice. The lower bound on $\psi$ gives $\int N\,d\mu\ge c' p_0$, with $c'>0$ fixed.

Take a set $A$ of $\mu$-mass $(1-\eta)p_0$, for small fixed $0<\eta\le1/2$. If $B$ has enough mass, take an initial part of $B$ in a chosen circular order. Otherwise take all of $B$ and fill the balance from $J_{m_0}\setminus B$, $m_0$ nearest $b$. This is possible since $\mu(J_{m_0})\gg w\gg p_0$. That last arc gives at least $\varphi(0)-o(1)$ in the scaled density. In both cases $A$ consists of $O(\sqrt t)$ intervals of combined length $O(p_0)$, and
\[
        F\int_A G_H\,d\mu\ge
        \left[(1-\eta)\varphi(0)+c\min(1/2,c')-o(1)\right]p_0 .
\]
Choose $\eta$ so the bracket exceeds $\varphi(0)$ by a fixed amount. Lemma~\ref{heights} gives cost $<p_0$, and after scaling by $F$ its additive errors on the source side are $O_N(p_0 t^{1/2-N}+F\sqrt t\,X^{-c_1})=o(p_0)$ since $c_1>a$ and $F$ is bounded. Multiplicative errors can be taken uniformly on each interval and preserve the fixed margin. Use disjoint half-open pieces at the seam and along the union. This contradicts the one-budget upper bound.
\end{proof}

Every cap $w=X^{-\rho}$ with $0<\rho\le.4$ passes by elementary separation. Every fixed positive multiple of $t^{-1/2}$ fails by Dirichlet with $C$ sufficiently large. For $w=t^{-B}$ the criterion holds if $B>\tau/2$ and fails if $B<\tau/2$. For failure take $t=j^2$ along returns with $\|j\lambda\|=o(j^{-2B})$. At equality it holds precisely if $L_*=\infty$. Indeed then $d_C t^{\tau/2}\to\infty$ for every fixed $C$. Otherwise take $j^\tau\|j\lambda\|$ bounded, $t\sim c j^2$ with $c$ small enough and $C>1/\sqrt c$. Rounding $2^t$ is harmless. Thus \cite{Periods} identifies the exact power of $t$ in this criterion as $1/2$ and excludes equality.

\section{Wider intervals and the critical case}\label{sec:wide}
We prove Theorem~\ref{crit}. Here every $\Delta$ is bounded below by a fixed inverse power of $t$, so in \eqref{mass} one may absorb $\Delta^{-1}$ into an arbitrary inverse power error.

\subsection{Reduction to arc concentration}
The Fourier argument here follows the strict-arrival calculation of Plasma L15591 \cite{Plasma}. The transfer lemmas are what let us use this argument on the whole landing integer, with arbitrary tests of mass comparable to $X^{-a}$.
In the Gaussian with parameter $H-h$, translate the center by the nearest integer to its difference from $b$. Translation by an integer rotates the circle. On $|k-b|\le\sqrt t\ln t$ the translated weights are bounded by the $H$ weights times
\[
                (1-\delta/.01)^{-1/2}(1+O(t^{-1/2}\ln t)).
\]
Use the larger variance in both exponentials and note the residual shift is at most $1/2$. Tails cost every inverse power. For $\Delta=o(1)$ the source density is $(1+O(\Delta))/\Delta$. For $\Delta$ bounded below, $G_H\to1$ uniformly, since all nonzero fixed Fourier coefficients of $\Omega_H$ tend to zero and the densities have bounded variation. Approximation on a fixed mesh yields the necessary uniform arc discrepancy. These alternatives cover every subsequence. Equations \eqref{mass} and \eqref{base}, followed by $\delta\downarrow0$, give $L^+\le(1+o(1))U_*$.

For the converse choose a near-maximizing arc. If its length is bounded below then $U_*=1+o(1)$ on this subsequence, and one may use the full octave by \eqref{real}--\eqref{reference}. Otherwise enlarge the arc at both ends by $10X^{-a/2}$. This costs a vanishing relative fraction of its length. Every log width from $\ell$ to one is available by ending $I$ at $2X$. Choose the enlarged width. Some translate of the resulting test then satisfies $G_H(s)\ge(1-o(1))U_*$ on an interval of length at least $X^{-a/2}$, since the entire original arc remains covered. Split at the seam if necessary. Choose a subinterval $J$ with $\int_J\psi=2X^{-a}$. By \eqref{real}--\eqref{reference} it defines an admissible event giving the matching ratio. The same choice of $J$ works in the full-octave case.

\subsection{The shortest return}
The lattice of $(\ell k,\sqrt t(k\lambda-j))$, $k,j\in\Z$, has covolume $V_0=\ell\sqrt t$ and shortest nonzero sup length $S$ for large $t$. Indeed $S\ll\sqrt{V_0}$ by Dirichlet, and the vertical generator has length $\sqrt t$. A sup ball of radius $R$ contains
\[
                      O(1+R/S+R^2/V_0)
\]
points. A shortest vector is primitive. Lines parallel to it through lattice points have separation equal to the covolume divided by its Euclidean length. Count lines and points on each, using $S^2\ll V_0$.

Poisson summation gives $|\widehat\Omega_H(k)|\ll\sum_j e^{-c't(k\lambda-j)^2}$. Majorize an arc of length $\Delta\ge\ell$ by enlarging each end by $\Delta$ and convolving with a smooth probability bump of radius $\Delta$, then periodizing. The Fourier coefficients divided by $\Delta$ are $O_N((1+|k|\Delta)^{-N})$. The lattice count on dyadic shells gives $U_*\ll1+1/S+1/V_0$. Conversely the whole circle gives 1 and the largest atom gives $\gg1/V_0$. If $S\le1/10$, take a minimizing $k$. Multiplying the rotated points with indices within $\sqrt t$ of $b$ by $k$ puts a positive fraction of the mass inside an arc of length $4S$. Its inverse consists of $k$ arcs of length $4S/k\ge\ell$. One has average $\gg 1/S$.

For $S\ge1$ a signed bound is needed. For every subarc of length at most $\Delta$, smooth the upper and lower brackets at radius $\Delta/(4S)$, using zero if the inner arc is empty. Their integrals change by $O(\Delta/S)$, hence by $O(1/S)$ after division by $\Delta$. At $k\ne0$ the Fourier coefficients divided by $\Delta$ are bounded by
\[
 C_N\min(1,(|k|\Delta)^{-1})(1+|k|\Delta/S)^{-N}.
\]
When $|\ell k|\ge S/2$ extract $O(1/S)$, then sum against the Gaussian bound on boxes of side $S/2$, each containing at most one lattice point. For $|\ell k|<S/2$ the second coordinate has modulus at least $S$, giving $O(e^{-c''S^2})$. These estimates hold also for $H/2\le r\le H$. Partial summation against $W$ gives $|G_r(s)-1|\ll1/S$ uniformly in $s$, in particular for $r=H-h$ and $s=h$. The errors in \eqref{mass} and \eqref{base} are admissible since $S\ll t^{1/4}$. Thus $\mathcal R\ll 1/S$.

If $S\le C$ while $1/S$ and $1/V_0$ stay bounded, a minimizing $k$ goes to infinity and $k\ell\le C$. The nearest term of the Gaussian Fourier transform gives $|\widehat\Omega_H(k)|\gg_C1$. Choose $\Delta\ge\ell$ with $k\Delta$ a half-integer at most $C+1$. The moving average on arcs of length $\Delta$ has a nonconstant coefficient bounded away from zero. Its mean is one, so its maximum exceeds one by at least half that coefficient's magnitude. This choice of width avoids exact cancellation at the minimum allowed width. For the unbounded case use $\mathcal R\le\max(1,L^+-1)$ and $\mathcal R\ge L^+-1$. This completes the proof.

At $\beta=\theta$ the product $(\ell k)^\tau\sqrt t\,\|k\lambda\|$ is comparable to $k^\tau\|k\lambda\|$. In the reverse direction take
$t=(k/\|k\lambda\|)^{1/(\beta+1/2)}$ and round $2^t$ to the nearest integer. This balances the two coordinates to within fixed factors. Bounded shortest vectors require $k\to\infty$, proving the three alternatives. More generally for $\beta>\theta$,
\[
 \limsup\frac{\ln\mathcal R}{\ln t}
 =\max\left\{\beta-\tfrac12,\ \frac{\tau\beta-1/2}{1+\tau}\right\}.
\]
Indeed $\|k\lambda\|\gg k^{-s}$ for $s>\tau$ gives $S\gg_s t^{(1/2-s\beta)/(1+s)}$. Balance at indices with $\|k\lambda\|=k^{-\tau+o(1)}$ for the reverse bound. The same lower estimate for $S$ gives convergence when $\beta<\theta$.

\section{Two clocks from a rounded observation}\label{sec:clocks}
There is a finite deterministic counterpart to the separation of arcs. It applies to arbitrary dates and uses integer inequalities alone.

\begin{theorem}[Finite clock recovery]\label{decoder}
Let $X,B,D,K,R$ be nonnegative integers. Two starts in $[X,X+B]$ are observed at possibly different dates $d,e\le D$, with odd counts in $[K,K+R]$. For integers $x,W\ge0$, use the following separation test. For $0\le i\le D$, $0\le l,j\le R$ with $i\ne0$ or $l\ne j$, require the closed intervals
\begin{equation}\label{sep}
            2^i3^l[x,x+W]\quad\text{and}\quad 3^j[x,x+W]
\end{equation}
to be disjoint as real intervals. Take nonnegative integers $v,E$, with $v$ the common lower reading. In either of the following cases the dates and the two odd counts agree.
\begin{enumerate}
\item Each observed site lies in $[v,v+E]$ and the test holds for
$x=X$, $W=B+2^D(E+1)$.
\item Both sites $z$ satisfy $v\le z$ and $Mz\le(M+1)v$ for an integer $M\ge1$. The test holds for $x=MX$, $W=X+(M+1)(B+2^D)$.
\end{enumerate}
In either case $3^R W<x$ is sufficient for the separation test.
\end{theorem}
\begin{proof}
Induction gives $3^k n\le 2^dT^d n\le3^k(n+2^d)$, with $k=J_d(n)$. In case 1 this puts $2^d(v+E)$ in $3^k[x,x+W]$. In case 2 it puts $2^d(M+1)v$ in the corresponding interval. For $d\le e$ multiply the first enclosure by $2^{e-d}$ and cancel the common $3^K$. The two intervals now intersect, forcing $d=e$ and equality of counts by \eqref{sep}. The smaller of the two integer multipliers in \eqref{sep} is at most $3^R$. Distinct multipliers differ by at least one, so $3^R W<x$ suffices. Equality of multipliers forces $i=0$ by parity and then $l=j$.
\end{proof}

The finite comparison uses no estimate on the rate of return of $\lambda$. For sources of relative width $O(t^{-B_0})$ with $B_0>s$, a stricter range than in Theorem~\ref{thin}, a reading with $O(\log t)$ bits determines both clocks. Apply case 2 with $K=0$, $R=D=\lfloor t/2\rfloor$, integer source bounds from $I$, and $M=\lceil t^{B_0}\rceil$. The relative width in \eqref{sep} is $O(t^{-B_0})$. The logarithms of the multipliers differ by $|i-(j-l)\lambda|\gg t^{-s}$ whenever distinct. Thus the test holds. Binning $(Y/2,Y]$ into intervals of integer length at most $Y/(4M)$ supplies the common reading. In fact both clocks are recovered for \emph{every} path entering by $D$. Since $\lg(\lg X)$ bits grow very slowly, the clock information is accessible at much coarser precision than the integer itself. This need not resolve the small fractions of bands used by an optimal test at very small budgets.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{figures/clocks.pdf}
\caption{A finite illustration with $X=2^{10000}$, $Y=2^{9900}$ and $B=2^{9900}$. The left plot uses 4,096 sampled starts. The right plot shows the odd counts recovered from the bin index on the same sample. The separation test covers all starts in this interval up to the given deadline.}\label{fig:clocks}
\end{figure}

For Figure~\ref{fig:clocks} take $M=2^{16}$, $D=R=1600$, $K=0$. After cancellation it suffices to compare each $3^j$ with the two neighboring powers of two in range, since $W<x$. Exact integer arithmetic verifies the separation test. The program uses the lower reading on the grid of step $Y/2^{17}$, with a separate endpoint if needed. There are 1,366 bins compatible with the affine enclosures. The sample used 303 bins and 303 distinct clock pairs. All 4,096 observations decoded correctly, with latest entrance at step 904. No sample entered the censoring branch. The finite example concerns clock recovery, not the limiting size of \eqref{budget}.

\paragraph{Formal scope.}
Lean proves Theorem~\ref{decoder}, including the sufficient size test. Its observation parameters are natural numbers. The relative version also permits the degenerate case $M=0$. The computations in Figure~\ref{fig:clocks} are separate.

\section{A lower bound for Tao's two windows}\label{sec:tao}
We adapt the harmonic powers and stopped martingale in Plasma's treatment of entrance rates \cite{Plasma}. A lower bound against a third reference law would not by itself separate two sources. Here the first forced step and the final removal of powers of two cancel exactly at a harmonic root, leaving the endpoints of the two windows visible. The lower bound uses no inverse rows.

Use a new cutoff $x$, $t=\lg x$, $\alpha=1.001$ and $c_j=\alpha^j-1$. For $i=1,2$ sample an odd $n$ in $[x^{\alpha^i},x^{\alpha^{i+1}}]$ with mass proportional to $1/n$. Record the first odd iterate at most $x$ under the Syracuse map (take the odd part of $3n+1$), recording 1 on failure. Write $D(x)$ for the total variation distance of the two output laws, using half the first norm. Tao's convention in (1.9) is $2D(x)$.
\begin{theorem}\label{obstruction}
For an unbounded sequence of positive integer cutoffs,
\[
                          D(x)\gg(\lg x)^{-3/2}.
\]
In particular the bound $O(x^{-b_0})$ for any fixed $b_0>0$ suggested after \cite[(1.20)]{Tao} fails for precisely those windows.
\end{theorem}
\begin{proof}
Put $a'=\lambda-1$ and $\phi(z)=(e^z+e^{-a'z})/2$. Near frequency $2\pi q$, set $\delta_q=q\lambda-\operatorname{nint}(q\lambda)$ with nearest integer $\operatorname{nint}$. For $|\delta_q|$ small there is a root $\phi(z_q)=1$ with
\[
 z_q=2\pi i q+w(\delta_q),\qquad
 w(\delta)=\frac{\pi i}\gamma\delta+
             \frac{\pi^2}{2\gamma^3}\delta^2+O(|\delta|^3).
\]
Indeed $\gamma w-\pi i\delta+\log\cosh(\lambda w/2+\pi i\delta)=0$, and the derivative in $w$ is $\gamma$ at zero. Take convergent denominators $q\to\infty$ and set $t=L_0/\|\lambda q\|^2$ for a sufficiently large fixed $L_0$, rounding $2^t$ to the nearest integer and resetting $t$. Thus $q\ll\sqrt t$ and $\Re(z_q)t\to\pi^2 L_0/(2\gamma^3)$.

Start the continuous walk uniformly in log height $[c_i t,c_{i+1}t]$ above $x$. Force the first step odd, increasing the height by $a'$, and thereafter subtract fair drops $1,-a'$. At the first nonpositive height, subtract a further independent $J$ units with $\PP(J=j)=2^{-j-1}$ for $j\ge0$. This strips the remaining powers of two. Starting just after the forced odd step, with $z=z_q$, the exponential of minus $z$ times height is a bounded martingale up to the first crossing, since overshoot is at most one and the drift gives almost sure passage. The expected exponential after stripping is
\[
 \frac{e^{-za'}}{2-e^z}
 \frac{e^{-zc_i t}-e^{-zc_{i+1} t}}{(c_{i+1}-c_i)t z}.
\]
Subtract the two expressions. By choosing $L_0$ large, the term at the first endpoint dominates the other three in modulus. Its numerator has modulus bounded below by a fixed positive constant and the prefactor $e^{-za'}/(2-e^z)$ equals one because $\phi(z)=1$. The difference is $\gg1/(qt)$.

For the integer experiment reveal $\lfloor t/10\rfloor$ shortcut bits. The parity bijection, now restricted to odd starts, and reciprocal summation on log bins of width at most $2^{-t/5}$ give a coupling to the continuous height and independent fair bits after the first, with exponentially small failure probability. Use $O(t2^{t/5})$ bins and error $O(1/x)$ per bin and class. Until crossing the log errors accumulate to $O(t/x)$. A union bound with the independent real height excludes any decision within $O(t/x+2^{-t/5})$ of the boundary at exponentially small cost. Failure to cross by half the horizon also has exponentially small probability by the binomial tail since $\gamma/20>c_3$. The remaining bits suffice to strip the twos except for a geometric tail of the same order.

Use the test $e^{-z\lg(y/x)}$ on $-t/10\le\lg(y/x)\le0$, zero elsewhere. Censor crossings after half the horizon and strips of length $J\ge\lfloor t/20\rfloor-1$, even if some bits would remain. Both costs, including the model exponential weight, are exponentially small by independence of the geometric tail and $\Re z=O(1/t)$. On the remaining paths the landing lies above the lower test cutoff in both experiments. The test is uniformly bounded, with derivative $O(q)$ in log coordinates. Thus the integer error is negligible compared with $1/(qt)$. Variation duality gives the assertion.
\end{proof}

\subsection{An integer proof verified in Lean}\label{sec:strips}
There is another way to separate the windows. Move all three endpoints slightly. The two windows exchange a thin middle interval, while gaining or losing thin intervals at their outer ends. After discarding a small fraction of starts from each strip we can make the middle landing set disjoint from both outer landing sets.

\begin{theorem}\label{stripthm}
For each integer $n\ge40$ there is an even integer $r$ with
\[
 2^{2^n}\le r\le 2^{2\cdot2^n},\qquad D(r^{10^9})\ge 2^{-167-n-\lceil n/2\rceil}.
\]
In fact a single set of odd landings witnesses the bound at that cutoff.
\end{theorem}
\begin{proof}
Write $P=10^9$ and $(a_1,a_2,a_3)=(1001000000,1002001000,1003003001)$. Then $a_i=P\alpha^i$ for $\alpha=1.001$. The left and right samples use odd starts in $[r^{a_1},r^{a_2})$ and $[r^{a_2},r^{a_3})$. Moving the base from $r$ to $r+s$ changes both samples. Use local parameters
\[
 t=2^n,\quad s=2^t,\quad h=8000000t,\quad F=40h,\quad
 T_*=2^{32}t,\quad L=2^{34}s.
\]
Put $U=2^{\lceil n/2\rceil}$, $W=2^{40}U$, $M=2^{48}U$, $R=2^{130}Us$. Try the even bases $r=R+4Li$, $0\le i\le M$. Then $r+s\le 2R\le s^2$, and $r^e\le 2R^e$ for $0\le e\le2^{31}$ since $2e(r-R)\le R$ and $R(r^e-R^e)\le e(r-R)r^e$. For each $a=a_i$ consider the strip
$[u,v)=[r^a,(r+s)^a)$. Power differences give
\[
 su\le r(v-u)\le asv\le 2^{33}su,
\]
since $as\le r/2$ implies $v\le2u$. We have $2^F r\le u$, hence $v-u\ge 2^F$. Every integer $m$ in the strip satisfies
\[
 m+2^F\le 4u\le \min(2^h r^P,2^{T_*}),\qquad
 m+2^F\le u(1+L/r),
\]
using $a-P\le3100000$ and $r\le2^{2t}$.

Call $m$ slow if $|2J_d(m)-d|\ge W$ for some $d\le F$. For an arithmetic progression of length $l$ and positive odd step let $N_d(y)$ count starts hitting either barrier $\pm W$ by date $d$, starting the centered walk at $y\in\Z$, with overshoots allowed. We claim
\[
 W^2 N_d(y)\le (l+2^d-1)(y^2+d).
\]
This is immediate for $|y|\ge W$ or $d=0$. Otherwise pad an odd length by one and separate the two parities. After a step both progressions have odd step, lengths $\lceil l/2\rceil$ and starting scores $y\pm1$. Apply induction using $((y-1)^2+(y+1)^2)/2=y^2+1$. At $y=0,d=F$, since $W^2\ge2^{47}F$, at most $2^{-46}(v-u)$ starts are slow.

For a fast start $W\le8h$ implies $J_F\le24h$. Hence $T^F m\le x=r^P$ by the affine bounds of Section~\ref{sec:clocks} and $2\cdot3^{24}\le2^{40}$. At the first shortcut crossing $d\le F$, put $j=J_d$. The site lies in $(x/2,x]$, so
\[
 |2j-d|\le W,\qquad
 3^j R^{a-P}\le2^d\le16\cdot3^j R^{a-P}.
\]
Fix the exponent $a$ of the strip. For any two such counts $j\ge k$ with this same exponent, even at different grid points, division yields $4^{j-k}\le 2^{2W+4}3^{j-k}$. Since $4^3>2\cdot3^3$, we have $j-k<6W+15$. The subsequent halvings to the first odd landing $y$ at date $i$ preserve $2^i y$, so
\[
  3^j u\le 2^i y\le 3^j u(1+L/r).
\]

For two strips $a<b$, a shared fast landing forces, with $e=b-a$, $A=2^{i_b}3^{j_a}$ and $B=2^{i_a}3^{j_b}$,
\[
 Ar\le Br^e(r+L),\qquad Br^e r\le A(r+L).
\]
Record the choice of outer strip, $j_a-j_b$ modulo $12W+30$, and $i_b-i_a$ modulo four. For fixed $a,b$, the range of $j_a-j_b$ has diameter less than $12W+30$ by applying the count bound separately to each strip. Hence the first residue fixes this difference, however large its absolute value. Across the grid $A/B$ lies between $R^e/2$ and $4R^e$. Thus at a fixed count difference the possible date differences span at most three, and the second residue fixes the ratio exactly.

Each such description forbids at most one grid point. Indeed if $q\ge r+4L$ also satisfied these inequalities, $qr^e\le rq^e$ and the two bounds would give $q^2\le(r+L)(q+L)$, impossible. There are at most $8(12W+30)\le M$ descriptions. Select a surviving $r$.

Take as $E$ the odd landings at cutoff $x$ of all fast starts in the middle strip. Only odd starts enter the harmonic sums. Each strip has odd harmonic mass at least $s/(8r)$ by counting at least $(v-u)/4$ odd terms. Its slow mass is at most $2^{-46}(v-u)/u\le s/(32r)$. On moving to the new windows, test at cutoff $(r+s)^P$ by projecting back to $x$ and testing $E$. Projection gives exactly the original test on starts, including failures, since the default site 1 projects to itself.

If the left window had event probability $p$, its change times its new normalizer is the incoming selected mass minus $p$ times the incoming total, less the analogous expression for the outgoing strip. This is at least $(1-p)s/(8r)+ps/(8r)-2s/(32r)=s/(16r)$. The right probability falls by the corresponding amount after normalization. Each new normalizer is at most $T_*$, since the top endpoint is at most $2^{T_*}$ and each dyadic octave contributes at most one. Thus the signed gap increases by at least $2s/(16rT_*)$. By the triangle inequality, at one of the two cutoffs the absolute gap is at least $s/(16rT_*)\ge2^{-167-n-\lceil n/2\rceil}$. Both bases satisfy the required bounds.
\end{proof}

The Lean statements \texttt{tao\_scale} and \texttt{tao\_no\_power} use rational weights and binary tests. For every positive integer $m$ the latter makes $r|\mathrm{gap}|^m$ arbitrarily large, arbitrarily far out. The odd subsequence of shortcut iterates from an odd start is the Syracuse orbit. All endpoints here are even, so half-open integer intervals have exactly Tao's odd samples. A bound $D(x)\le Cx^{-b_0}$ would bound the displayed product for $10^9 b_0 m\ge1$. This last translation to real powers is outside Lean. Since $\lg x\asymp 2^n$, the formal witnesses give the same lower exponent $3/2$ as Theorem~\ref{obstruction}.

\paragraph{From witnesses to natural density.}
For an integer $x\ge1$ let $m_x=\lfloor\lg x\rfloor$ and
$C(x)=(m_x+1)(\lfloor\sqrt{m_x}\rfloor+1)$. In particular $C(x)\sim(\lg x)^{3/2}$. In the next theorem the cutoff ranges over all positive integers.

\begin{theorem}[Integer cutoffs, verified in Lean]\label{dense}
For every integer $n\ge0$ and integer $X\ge2^{(2^{40}+4n)P}$ with $P=10^9$,
\begin{equation}\label{dyad}
 2^n\#\left\{X\le x<2X:D(x)<\frac1{2^{100+n}C(x)}\right\}
 \le 2^{65}(n+1)X.
\end{equation}
For every $w:\mathbb N\to\mathbb N$ tending to infinity, a set of natural density one of cutoffs $x$ admits a binary test with absolute probability gap at least $1/(w(x)C(x))$.
\end{theorem}
This is an asymptotic bound with a very large explicit starting scale. No monotonicity of $w$ is required. The set of exceptions may depend on $w$. Lean's \texttt{tao\_dyadic} counts failures to exhibit such a test at the stated threshold, and \texttt{tao\_density\_one} gives the limit of the exceptional fraction among $1,\ldots,N$. On a countable set the positive support of the difference realizes the variation distance. For a positive real function $\omega(x)\to\infty$ take $w(x)=\lfloor\omega(x)/4\rfloor$. Since $C(x)\le4(\lg x)^{3/2}$ for $x\ge2$, we obtain $D(x)\ge1/(\omega(x)(\lg x)^{3/2})$ off a set of density zero. This last conversion is outside Lean.

\begin{proof}
The proof uses the same three exponents as Theorem~\ref{stripthm}. The two sources now include both endpoints. Set
\[
 R=\lfloor X^{1/P}\rfloor,\qquad r=\lfloor x^{1/P}\rfloor,\qquad
 t=\lfloor\lg R\rfloor,\qquad V_0=\lfloor\sqrt t\rfloor+1.
\]
All roots in the formalization are integer roots. Writing $J(z)$ for the largest $m$ with $m^P\le z$, the inclusive lower endpoint at exponent $a/P$ is $J(x^a-1)+1$ and the exclusive upper endpoint is $J(x^a)+1$. In particular, an odd integer lying on the shared boundary belongs to both samples.

Use the auxiliary half-open samples with base $r$ and cutoff $r^P$, even when $r$ is odd. Each adjusted endpoint $u$ satisfies
\[
 r^a\le u\le(r+1)^a,\qquad r(u-r^a)\le2^{33}r^a
\]
by the power-difference inequality used above, since $a\le2^{31}$ and $r\ge2^{34}$. A binary test at $r^P$ pulls back to $x$ by projection. Changing the endpoints then perturbs its gap by at most $2^{40}/r$. Indeed each boundary has harmonic mass at most $2^{33}/r$ and the new upper endpoint is at least $8$ and at least twice the new lower endpoint. The new normalizer is therefore at least $1/8$. Subtract the two normalized averages using the same change-of-mass identity as before, for each window.

Write $K=2^{100+n}tV_0$. Let $S$ be the distinct roots $r$ of exceptional cutoffs in \eqref{dyad}, using the binary-test formulation. Each such cutoff also fails at threshold $1/K$, since $tV_0\le C(x)$. We have $R\le r\le2R$ and $r^P\le 2X\le4R^P$, since $(R+1)^P\le2R^P$. Thus $r^e\le2R^e$ for every $e\le3100000$, which covers all differences of exponents used in the collision argument.

Take $W=2^{40}V_0$, $h=8000000t$, $F=40h$, $T_*=2^{32}t$ and
\[
 H_0=\left\lfloor\frac{R}{2^{60+n}V_0}\right\rfloor .
\]
We have $t\ge2^{40}+4n$, hence $W\le8h$, $W^2\ge2^{47}F$ and $H_0\ge2^{81}t$. For the last inequality use $tV_0\le 2^{6+\lfloor t/4\rfloor}$, from $v^2\le2^v$ for $v=\lfloor t/4\rfloor$. In particular
\[
 2^{34}2^n H_0\le R,\qquad 2^{41}K\le R,\qquad 64RT_*\le KH_0 .
\]
For $r,r+s\in S$ with $H_0\le s\le2^n H_0$, a collision between fast paths from the middle and an outer strip must occur. Otherwise the two-window comparison gives a test with gap at least $s/(16rT_*)\ge2/K$ at one auxiliary cutoff. The endpoint perturbation costs at most $1/(2K)$, contradicting membership in $S$.

For $i<n$ put $H_i=2^i H_0$. If the separation is between $H_i$ and $2H_i$, enlarge the tolerance in the collision inequalities from $2^{34}s$ to $2^{35}H_i$. For each of the $8(12W+30)\le2^{48}V_0$ possible descriptions, the associated left roots then lie in an interval of length less than $2^{37}H_i$, by the separation argument in Theorem~\ref{stripthm}.

Classify each $r\in S$ by the smallest $i<n$ for which a later point has separation in $[H_i,2H_i]$, if such an index exists. There is no separation from this $r$ in $[H_0,H_i)$. For a fixed index and description start at the least associated root and split its range into $2^{37}$ cells of length $H_i$. Within one cell equal residues modulo $H_0$ are impossible for distinct classified roots, trivially so when the cell has length $H_0$. For the unclassified points use cells of length $2^nH_0$ and the same residues. Consequently
\[
 \#S\le n\,2^{48}V_0\,2^{37}H_0+
       \left(\left\lfloor\frac{2R}{2^nH_0}\right\rfloor+1\right)H_0
 \le \frac{2^{30}(n+1)R}{2^n}.
\]
Each root accounts for at most $(r+1)^P-r^P\le2^{35}X/R$ integer cutoffs by the power-difference bound. This proves \eqref{dyad}.

For any positive integer $M$, choose $n$ so that $8M\,2^{65}(n+1)\le2^n$. Eventually $w(x)\ge2^{100+n}$, so every sufficiently late octave has at most $X/(8M)$ exceptions. Split $1,\ldots,N$ after $\lfloor N/2\rfloor$ and bound the upper part by the octave starting at $\lfloor N/2\rfloor+1$. Iterating gives at most $N/(4M)+O_M(1)$ exceptions for fixed $w$. Let $M$ tend to infinity.
\end{proof}

\subsection{How often can the two laws be closer?}\label{sec:packing}
A single harmonic test may almost cancel when both window lengths are close to whole periods. We use a multiple of its frequency to enlarge the phase difference and a further frequency to bound how small the discrepancy can become. This also yields a sharp count of the exceptional cutoffs, without an irrationality measure.

\begin{theorem}\label{packthm}
Put $t=\lg x$, $Z(x)=t^{3/2}D(x)$ and $T=\lg X$. Uniformly for all $0<\varepsilon\le1$ and all sufficiently large $X$,
\begin{equation}\label{sharpcount}
 \#\{x\in[X,2X]\cap\Z:Z(x)\le\varepsilon\}
       \ll \frac{X\varepsilon}{\sqrt{\ln(2/\varepsilon)}} .
\end{equation}
If the partial quotients of $\lambda$ are unbounded this order is attained along some $X\to\infty$, $\varepsilon\to0$. For any $\omega(x)\to\infty$, $D(x)\ge(\lg x)^{-3/2}/\omega(x)$ on a set of natural density one.
\end{theorem}
\begin{proof}[Proof of the upper bound]
Choose one reduced Dirichlet approximant $p/q$ for the octave, with $q\le\sqrt T$ and $d=|q\lambda-p|\le T^{-1/2}$. For example take the last convergent denominator $q\le\sqrt T$, so the next denominator $Q>\sqrt T$ and $d<1/Q$. Then $q\to\infty$, $qd\le1$. Set
\[
 y=\sqrt t/q,\quad \xi=\sqrt t\,d,\quad
 \kappa=1+(q\lambda-p)/(2\gamma q),\quad
 \rho=1001/10^9,\quad \theta=\|\rho\,q\kappa t\|.
\]
Since the distinct integers $3^q$ and $2^p$ differ by at least one,
\[
 d\ln2=|\ln(3^q)-\ln(2^p)|
 \ \ge\ 1/\max(3^q,2^p)\ \ge\ 1/(2\cdot3^q).
\]
This is the elementary bound needed in place of a polynomial frequency restriction.

For $k\ge1$ with $k=\exp(o(t))$ and $\delta_k=k\lambda-\operatorname{nint}(k\lambda)=o(1)$, the root $z_k$ of Section~\ref{sec:tao} has $\sigma_k=\Re z_k\asymp\delta_k^2=o(1)$, $|z_k|\asymp k$, and
$\Im z_k=2\pi(k+\delta_k/(2\gamma))+O(|\delta_k|^3)$. The same coupling gives
\[
 2D(x)e^{\sigma_k t/10}\ \ge\
 \frac{e^{-c_1\sigma_k t}}{t|z_k|\,b_1 b_2}
 \big|P(\exp(-\rho t z_k))\big|-O(e^{-ct}),
\]
where
\[
 P(u)=b_2-(b_1+b_2)u^{1000}+b_1u^{2001},
\]
with $b_1=c_2-c_1=1000\rho$, $b_2=c_3-c_2=1001\rho$. This follows by direct subtraction, including the exact cancellation of the forced odd start and final stripping. Here $t\sigma_k$ can grow. With the same censoring as in Theorem~\ref{obstruction}, the supremum of the test is at most $e^{\sigma_k t/10}=e^{o(t)}$. The derivative on retained paths is $O(k e^{\sigma_k t/10})=e^{o(t)}$. The model tail after a strip of length at least $\lfloor t/20\rfloor-1$ is $O((e^{\sigma_k}/2)^{\lfloor t/20\rfloor-1})$, exponentially small, and the other errors stay exponentially small. The implicit constant $c>0$ can be fixed uniformly over the three test families below. Their main terms when used are all at least $e^{-o(t)}$. The expansion of the analytic root from Section~\ref{sec:tao} depends on $k$ only through $\delta_k$.

\paragraph{Three choices of frequency.}

First take $m=\lceil B/\xi\rceil$ for sufficiently large fixed $B$ and $k=mq$. Here $B\le\sqrt t|\delta_k|\le B+2$ and there is no wrap. Also $k\ll1/d\ll3^q=e^{O(\sqrt t)}$. Thus $t\sigma_k$ is bounded above and large enough to force $|P|\ge b_2/2$ by domination of the first endpoint. The inequality gives $Z\gg y/m\gg y\xi$.

Next, for $\theta\ge C\xi$ take $m=\lceil1/(4\theta)\rceil$. Then $1/4\le m\theta\le1/2$ and $m\le1/(2\theta)$. Thus $m\xi\le1/(2C)$, $k=mq\le e^{O(\sqrt t)}$, and $t\sigma_k=O(C^{-2})$. The point $\exp(-\rho t z_k)$ differs from $\exp(-2\pi i m\rho q\kappa t)$ by $O(C^{-2}+t^{-1/2})$, using $\delta_k=m(q\lambda-p)$. The latter lies in a compact arc excluding 1. The polynomial has no unit-circle zero there. Equality in the triangle inequality would require $u^{2001}=u^{1000}=1$, whence $u=1$. Fix $C$ large enough, then take $T$ large. This gives $Z\gg y/m\gg y\theta$. When $\theta<C\xi$ the first case already suffices.

Finally choose a fixed large integer $M$ and solve $kp\equiv M\bmod q$ with $1\le k<q$ (eventually $q>2M+2$). Since $qd\le1$, the signed residual is $\delta_k=(M+k(q\lambda-p))/q$, lying between $(M-1)/q$ and $(M+1)/q$. This is an elementary way to get the second direction without any ambiguity about adjacent convergents. Thus $t\sigma_k\asymp M^2 y^2$, large enough for first-endpoint domination and $o(t)$ because $q\to\infty$. Including the test norm factor now gives $Z\gg y e^{-C' y^2}$.

Together
\begin{equation}\label{eq:harmoniclower}
 \boxed{Z(x)\gg y\left(\xi+\theta+e^{-C' y^2}\right).}
\end{equation}
All three bounds remain valid for a single $t$ with $q\le\sqrt t$, $d\le 1/\sqrt t$. Such denominators tend to infinity with $t$ since $\|q\lambda\|$ has positive minimum on every finite set of positive integers.

\paragraph{Counting cutoffs.}

Write $y_0=\sqrt T/q\ge1$, $E=\{x\in[X,2X]\cap\mathbb Z: Z(x)\le\varepsilon\}$, $0<\varepsilon\le1$. If $E\ne\varnothing$, then $y_0\gg\sqrt{\ln(2/\varepsilon)}$, since $y_0\le y\le\sqrt2 y_0$. The second bound confines $\rho q\kappa t$ within $O(\varepsilon/y_0)$ of integers. On the interval $T\le t\le T+1$ this is a union of $O(q)$ intervals of total length $O(\varepsilon/y_0)$ because $\rho q\kappa\asymp q\to\infty$. The derivative of $2^t$ is $O(X)$, hence $|E|\ll X\varepsilon/y_0+q$. For nonempty $E$, the first bound gives $\varepsilon/y_0\gg\sqrt T\,d\gg\sqrt T\,3^{-q}$. Therefore $q=o(X\varepsilon/y_0)$ uniformly, including exponentially small budgets. Consequently
\[
 |E|\ll X\varepsilon/y_0\ll X\varepsilon/\sqrt{\ln(2/\varepsilon)}.
\]
The density assertion follows by fixing $\varepsilon$, summing dyadic intervals and then letting $\varepsilon\downarrow0$. Sharpness follows in Section~\ref{sec:equiv}. Appendix~\ref{sec:elem} gives a purely counting proof of a weaker bound sufficient for the same density assertion.
\end{proof}

\subsection{One scale in the two experiments}
The arithmetic criterion for entrance rates in \cite{Plasma} suggests a common scale for Theorems~\ref{crit} and \ref{obstruction}. Let $A\ge1$ be fixed and let $w(t)>0$ decrease to zero with $w(t)\le2^A w(2t)$ eventually. Extend it by a positive constant to smaller arguments. Define
\[
             W_A(t)=\max_{k\ge1}\frac{1}{k(1+t\|k\lambda\|^2)^A}.
\]
Dirichlet gives $W_A(t)\gg_A t^{-1/2}$. Searching $k\le2^A\lceil\sqrt t\rceil$ suffices. No orbit computation is involved.
\begin{proposition}\label{common}
The following are equivalent as bounds at all sufficiently large scales:
\begin{enumerate}
\item $W_A(t)=O(w(t))$.
\item $L^+$ in Theorem~\ref{crit} is bounded at physical width $w(t)$.
\item $D(x)=O(w(\lg x)/\lg x)$.
\end{enumerate}
The equivalence holds also with both $O$'s changed to $o$ and the middle condition replaced by $\mathcal R\to0$.
\end{proposition}
\begin{proof}
Doubling implies $w(t)\gg t^{-A}$, so Theorem~\ref{crit} applies with $B_0>A$. Write $T_k=\|k\lambda\|^{-2}$. The first condition is exactly $\liminf_k k w(T_k)>0$. Necessity follows at $t=T_k$. For sufficiency use monotonicity for $t\le T_k$ and $w(T_k)/w(t)\le 2^A(t/T_k)^A$ for $t>T_k$ in the eventual range. Bounded $T_k$ cost $O(t^{-A})$. For little-oh the liminf must be infinite. The same argument handles all large $k$, and fixed $k$ are negligible by $w(t)\gg t^{-1/2}$ once the big-oh result holds.

This positive liminf is equivalent to $S$ bounded away from zero. Indeed a bounded candidate for $S$ has $T_k\gg t$ and hence $kw(T_k)\ll kw(t)$. Conversely if $kw(T_k)\to0$ along a subsequence, take $t=T_k/c_k$ with $c_k\to\infty$, $c_k=o(T_k)$, so slowly that $c_k^A k w(T_k)\to0$. For the vanishing version bounded $kw(T_k)$ gives bounded $S$ at $T_k$, and any bounded $S$ sequence produces bounded products. One can round $2^t$ upwards throughout by monotonicity and doubling. Since $S^2\ll\ell\sqrt t$, Theorem~\ref{crit} proves the equivalence with the second condition.

The proof of Theorem~\ref{obstruction} works at any indices with $kw(T_k)$ bounded, taking $t=L_0 T_k$. Here $k=O(T_k^A)$ by doubling, so the coupling still suffices. Its lower bound $D(x)\gg1/(kt)$ proves necessity of the first condition for the third, in both versions.

For sufficiency we need the following pointwise renewal bound for any interval $J$ with endpoints in $[ct,Ct]$ for fixed $0<c<C$:
\begin{equation}\label{renew}
     \nu(J):=\sum_{l\ge0}\PP(D_l\in J)=|J|/\gamma+O_{A,c,C}(W_A(t)).
\end{equation}
This implies the required $O(w(t))$ or $o(w(t))$ error. Here $D_l$ denotes the fair walk drop. We first apply the estimate, then prove it.

Put $I_i=[c_it,c_{i+1}t]$, $B_i=|I_i|$. Apply the partition at cutoff $x$ with $\delta<c_1/2$, $\sigma<\delta$ and deadline $\lfloor t/2\rfloor$. The prefix is nonempty and a forced odd step ensures a unit label. Write $R$ for a shift by one date at fixed count and $P$ for the fair recurrence operator. The odd rows are $C^o=(1-R/2)C$ since a prepended zero preserves strictness. Keep the formal empty term one, which does not contribute to the source. Then $E^o=(1-P)C^o=(1-R/2)E$ has total $K(z)/2$ and inherits the weighted tail bounds. For $h=\lg(z/x)$ the signed expansion gives
\[
 m_i(z)=\frac{2}{z\ln 2\,B_i}
 \sum_{r\le t^{1/3},j} E^o_{rj}(z)\,
       \nu(I_i-h-r+\lambda j)+e_i(z),
 \qquad \sum_z|e_i(z)|\ll_N t^{-N}.
\]
Indeed the source normalizer is $B_i\ln 2/2+O(1/x)$. Inverse harmonic weights incur relative errors $O_\sigma(1/x)$, with only boundedly many boundary labels per date and count. The deadline error is exponentially small by $\gamma/2>c_3$. Use $\nu(J)\ll1+|J|$ from the unit visit bound and $\sum_z1/z=O(t)$ to absorb the signed tails. The translated endpoints lie between $(c_1-\delta)t-O(t^{1/3})$ and $c_3t+O(t^{1/3})$. Thus \eqref{renew} gives $A_z(1+O_A(W_A(t)/t))$ up to the displayed errors. The normalization of either sample bounds the sum of $A_z$. Projecting to the odd landing and charging the discarded paths gives $D(x)\ll_A W_A(t)/t$.

\paragraph{Proof of the renewal estimate.}
Let $v=W_A(t)$, so $v\to0$ by irrationality and $v\gg_A t^{-1/2}$. For $b\asymp t$ and every interval $J\subset[0,1)$, including a singleton, we claim
\[
       \nu(b+J)=\gamma^{-1}\Omega_b(-b-J\bmod 1)+O(t^{-1/2}).
\]
Indeed for count $m$ only $l=\lceil b+\lambda m\rceil$ can contribute. Put $u=l-b-\lambda m$ and $y=(m-b/(2\gamma))/\sqrt b$. Then $l=b/\gamma+\lambda\sqrt b\,y+u$ and $2m-l=2\gamma\sqrt b\,y-u$. For $|y|\le\ln b$, Stirling yields
\[
  2^{-l}\binom lm=\gamma^{-1}g_b(m)
    \big(1+O((1+|y|^3)b^{-1/2})\big).
\]
The quadratic exponent changes by $O((1+|y|^3)b^{-1/2})$ and the next term is $O((1+|y|^4)/b)$. Summing the polynomial against the Gaussian avoids a logarithmic loss. Outside this range the binomial bound $\exp(-c'(m-b/(2\gamma))^2/(b+m))$ is summably negligible, as are negative Gaussian indices.

The discrepancy of $\Omega_b$ on all arcs is $O_A(v)$. Smooth upper and lower brackets at radius $v$, periodizing as in Section~\ref{sec:wide}. The means change by $O(v)$. Poisson summation bounds the nonconstant terms by a constant times
\[
 \sum_{k\ge1,\ j\in\Z} k^{-1}(1+vk)^{-N} e^{-c't(k\lambda-j)^2}.
\]
On the lattice $(x',y')=(vk,\sqrt t(k\lambda-j))$ we have $1/x'\le(1+(y')^2)^A$ for $k>0$. The shortest nonzero sup length is at least $2^{-A}$, considering $|y'|\le1$, $|y'|>1$ and $k=0$. Factor out $v$ using $k^{-1}=v/x'$ and take $N\ge2$. The remaining majorant has summable suprema over unit boxes. Hence the local renewal discrepancy is $O_A(v)$.

To pass from single units to arbitrary lengths without accumulating errors, put $F(y)=(-y)_+/\gamma$ and $P F(y)=\E F(y+D_1)$. The function
\[
 h_0(y)=\ind_{\{y\le0\}}-F(y)+PF(y)
       =\begin{cases}
          (1+y)/(2\gamma),&-1\le y\le0,\\
          (a'-y)/(2\gamma),&0<y\le a',\\
          0,&\text{otherwise}
        \end{cases}
\]
has bounded variation. Summing at $D_l-b$ telescopes the expectations of $F-PF$. The terminal term tends to zero by the binomial tail for fixed $b$. Apply the local estimate on the two adjacent units by partial summation. This gives
\[
 \nu((-\infty,b])=\frac b\gamma+\int h_0(y-b)\,d\nu(y)
   =\frac b\gamma+\frac{1+(a')^2}{4\gamma^2}+O_A(v).
\]
An open endpoint changes only $h_0(0)$, preserving the main terms. Subtraction proves \eqref{renew}.
\end{proof}

\subsection{Rates on every scale}\label{sec:rates}
\begin{theorem}\label{alls}
For any $s$ with $\|k\lambda\|\gg_s k^{-s}$, at every sufficiently large cutoff, $t=\lg x$,
\[
       t^{-1-s/2}\ll_s D(x)\ll_s t^{-1-1/(2s)}.
\]
In the experiment of Theorem~\ref{crit}, now $t=\lg X$, one has uniformly
\[
   \frac{1}{\ell\sqrt t}\ll L^+-1\le\mathcal R\ll_A\frac{W_A(t)}{\ell}.
\]
Consequently \cite{Periods} gives $D(x)=(\lg x)^{-3/2+o(1)}$ and
$L^+-1,\mathcal R=t^{o(1)}/(\ell\sqrt t)$ in the sense that each has this order up to subpower factors. For fixed $\beta>1/2$, $w=t^{-\beta}$, the latter two quantities are both asymptotic to $1/(\ell\sqrt{2\pi V})$.
\end{theorem}
\begin{proof}
Split $W_A(t)$ at $k=t^{1/(2s)}$ to get $W_A(t)\ll_s t^{-1/(2s)}$, using $s\ge1$. The upper bound for $D$ follows from \eqref{renew} and the odd-row expansion. For the lower bound take $1\le q\le\sqrt t$ with $d=\|q\lambda\|\le1/\sqrt t$ by pigeonholing. For a sufficiently large fixed $B$, take $k=q\lceil B/(\sqrt t\,d)\rceil$. There is no wrap for large $t$, so $\sqrt t\|k\lambda\|\in[B,B+1]$ and $k\ll_s t^{s/2}$. The product $t\Re z_k$ lies in a compact positive interval with lower endpoint as large as needed for the first harmonic endpoint to dominate. The coupling in Theorem~\ref{obstruction} still has exponentially small error for this polynomial frequency, giving $D(x)\gg1/(kt)$.

For the second experiment put $v=W_A(t)$. Use \eqref{renew} in the signed row expansion of Section~\ref{sec:comparison}, truncating at $i=t^{1/3}$. The translated endpoints are between positive multiples of $t$. Partial summation against $W$, of supremum and variation $O(1/\Delta)$, gives $Q=\gamma^{-1}+O_A(v/\Delta)$ there. To improve the reference comparison, use consecutive reciprocal windows with endpoints $X,X^{1.0004},X^{1.0004^2}$ and all starts. Their log lengths are comparable to $t$ and the largest exponent is below $1.001$. The same expansion, now divided by the length, gives $Q=\gamma^{-1}+O_A(v/t)$. The two endpoint counts and deadline bounds are unchanged in order. As before $\nu(J)\ll1+|J|$ suffices for the tails. Chaining these comparisons geometrically with $v\le1$ gives relative error $O(1/t)$ and absolute error $O(X^{-c})$, $c>a$, against the natural mean. Sum over the tested labels before dividing by the event probability. Both $1/t$ and $X^{a-c}$ are negligible against $v/\Delta$, proving the upper bound.

For a matching lower exponent take $k=q$ from the pigeonhole argument. Thus $k\to\infty$, $\Re z_k=O(1/t)$ and $\Im z_k=2\pi k+O(t^{-1/2})$. Test the octave with $f(y)=\exp(-z_k\lg(y/Y))$, zero elsewhere. On the first long reciprocal window, the stopped exponential gives expectation $O(1/(kt))$ by integration at the start. Here all bits are fair and there is no stripping. The integer coupling works through $\lfloor t/2\rfloor$ bits since the largest height is below $.011t$. For log bins of mesh at most $2^{-t/5}$ the total discrepancy costs $O(t2^{t/2+t/5}/X)$, with exponentially small boundary and derivative errors. Applying the improved reference comparison to the positive and negative parts of each component gives $|\pi_Y f|\ll1/t$. For a uniform source with log coordinates $[a_0,a_0+\Delta)$ relative to $X$, the same argument gives
\[
  P_I f=e^{-z_k(H+a_0)}\frac{\ln 2}{\ln 2-z_k}
              \frac{2^\Delta e^{-z_k\Delta}-1}{2^\Delta-1}+O(X^{-c'})
\]
for some $c'>0$. If $\ell\le1/2$ take $k\Delta$ equal to the least half-integer at least $k\ell$ and end the interval at $2X$. Otherwise use the whole octave. In the first case the phase is near an odd multiple of $\pi$, in the second the modulus of $2e^{-z_k}$ tends to two. The absolute difference is therefore $\gg\min(1,1/(k\ell))$, exceeding the reference error in order.

A level set of one signed component gives a difference of this order by boundedness and integration of level sets. If needed take the complement within the octave, whose total difference is at least $-O(X^{-c})$. Every reference atom is $o(p_0)$ by Lemma~\ref{heights}, and the total reference mass tends to one. If the set costs less than $p_0$, add disjoint filler costing between $p_0$ and $2p_0$, losing at most $2p_0$ in the difference. Split the resulting set greedily into pieces costing between $p_0$ and $2p_0$, merging any smaller final remainder with the last piece. Some piece has relative excess at least the total positive difference, since total cost is at most one. This proves the desired lower bound when $\ell\sqrt t$ exceeds a small fixed constant. Below that constant use the largest atom in $U_*$ and Theorem~\ref{crit}.

Finally take $s\downarrow1$ using \cite{Periods}. For the peak equivalent choose $1<s<2\beta$. The central atoms of $\Omega_H$ are spaced by at least $d_0\gg(\sqrt t\ln t)^{-s}\gg\ell$. An arc of length $\Delta\ge\ell$ contains at most $1+\Delta/d_0$ such atoms. The tails cost every inverse power. A shortest arc covering the peak yields the reverse inequality. Theorem~\ref{crit} gives the assertion since the ratio diverges.
\end{proof}

At $w=t^{-1/2}$, even if $\mathcal R$ is unbounded, its liminf is finite. Take $t=q_n^2$ at continued fraction denominators. For $1\le k<q_n$ best approximation gives $\|k\lambda\|\ge\|q_{n-1}\lambda\|>1/(2q_n)$. For $k\ge q_n$ the first lattice coordinate is bounded below. Hence $S\gg1$ on this subsequence.

\subsection{A formula down to the smallest discrepancies}\label{sec:osc}
Near a good rational approximation the walk nearly lives on a grid. Rounding each endpoint to that grid captures a large part of the discrepancy. Near exact alignment the small deviations from the grid matter too. Their size depends on the endpoint, so the three rounding errors are smoothed by three different Gaussians.

Use the notation in the proof of Theorem~\ref{packthm}. Let $p/q$ be a convergent with next denominator $Q$ and next partial quotient $A$. Write
\[
 \lambda_0=p/q,\qquad \delta_q=q\lambda-p,\qquad
 g=1-\lambda_0/2=\gamma\kappa,\qquad L=t/q^2,\qquad
 \beta=\rho q\kappa t\bmod 1.
\]
Here $\rho=1001/10^9$, $b_i=c_{i+1}-c_i$, $y=\sqrt L$, $\xi=\sqrt t\,|\delta_q|$ and $\theta=\|\beta\|$. For a standard normal $N$ put
\[
 a_i=\frac{\sqrt{c_i}}{2\gamma^{3/2}},\qquad
 S_i(v)=\E\{v+\xi a_i N\},
\]
\[
 H_{\beta,\xi}(v)=
 \frac{S_1(v)-S_2(v+1000\beta)}{b_1}
 -\frac{S_2(v+1000\beta)-S_3(v+2001\beta)}{b_2}.
\]
Braces denote fractional part. The shifts $1000$ and $2001$ are the cumulative window lengths in units of $\rho t$.

\begin{theorem}[The landing profile]\label{osc}
Suppose $A$ runs through new record partial quotients tending to infinity. Uniformly for $C_0\ln A\le L$ and $t<Q^2$, where $C_0$ is a sufficiently large absolute constant,
\begin{equation}\label{profile}
 2\kappa qt\,D(x)=(1+o(1))\int_0^1|H_{\beta,\xi}(v)|\,dv,\qquad
 \int_0^1|H_{\beta,\xi}(v)|\,dv\asymp \xi+\theta .
\end{equation}
In particular the estimate is relative even at alignment. For Diophantine control this theorem and the next corollary need only the classical finite irrationality bound \cite{Baker}.
\end{theorem}

\begin{proof}
We have $(Q+q)^{-1}<|\delta_q|<Q^{-1}$, hence $\xi\asymp\sqrt L/A$ and $\xi\le1$. Fix any finite $s$ with $\|q\lambda\|\gg q^{-s}$. Thus arbitrarily high inverse powers of $t$ in the signed-row estimates can be made $o(\xi/(qt))$ by choosing the order sufficiently large.

\paragraph{Renewal on the rational grid.}
Put $a=\lambda_0-1$, which stays in a compact subinterval of $(0,1)$. Let $\nu_0$ be the sum over dates starting at zero of the laws of the walk with equally likely drops $1,-a$. For $b\ge c_0 q^2$ we have
\[
 \nu_0((-\infty,b])=\frac{\lfloor qb\rfloor}{qg}
        +\frac{1+a^2}{4g^2}+\frac{1}{2qg}
        +O_{c_0}\!\left(\frac A q e^{-c b/q^2}\right).
\]
The constants are uniform on the indicated compact interval. Keep the right-closed endpoint because the arithmetic walk has atoms.

Set $Y=\lfloor qb\rfloor/q$ and $\phi(z)=(e^z+e^{-az})/2$. On $\Re z=-\sigma$ with $\sigma>0$ small and fixed, $\phi(-\sigma)<1$. The cumulative renewal mass equals the upward integral over one imaginary period of
\[
 \frac{e^{-Yz}}{q(1-e^{z/q})(1-\phi(z))}\,\frac{dz}{2\pi i}.
\]
Both geometric sums converge absolutely there. Integrating selects the lattice equation $l-\lambda_0 J_l+n/q=Y,\ n\ge0$. Move the line to $+\infty$, choosing endpoints away from poles. Periodicity cancels the horizontal edges. The right side vanishes and the original integral is minus the sum of residues. Only the imaginary-axis pole at zero occurs modulo the period, by coprimality. There are no poles between the starting line and that axis since $|\phi(z)|\le\phi(\Re z)<1$. At zero the coefficient of $1/z$ is
$-Y/g-(1+a^2)/(4g^2)-1/(2qg)$, giving the stated main terms.

Putting $w=e^{z/q}$, the equation $\phi=1$ becomes $w^p-2w^{p-q}+1=0$. Its degree is $p$, which already suffices as $p<2q$. The roots with $\Re z\ge0$ are simple since $|\phi'(z)|\ge(1-a)/2$. Those with real part at least a small fixed $\sigma_0>0$ contribute $O(q e^{-\sigma_0Y})$, using $q|1-e^{z/q}|\ge \sigma_0$.

For a remaining root $s+iy$, the identity
\[
 e^s(1-\cos y)+e^{-as}(1-\cos ay)=e^s+e^{-as}-2=O(s)
\]
implies $y=2\pi k+O(\sqrt s)$ and $ay=2\pi l+O(\sqrt s)$. Hence $s\gg\|k\lambda_0\|^2$. There is at most one such root per $k\bmod q$. Choose lifts with the same $k$, where $l$ is then uniquely fixed by the nearest integer to $ak$. The segment between the roots has $\Re\phi'(z)\ge g/2>0$ for small enough $\sigma_0$. Integrating the derivative along the segment proves uniqueness. The class $k=0$ contains only the zero pole. Choose $\sigma_0$ small enough also that $|y-2\pi k|\le\pi/2$.

For $k'=\min_{n\in\mathbb Z}|k-nq|>0$, $q|1-e^{z/q}|\gg k'$. Put $j=q\|k\lambda_0\|$. By best approximation between successive convergent denominators and the bound on previous partial quotients (since $A$ is a record),
\[
  \frac1{(A+2)k'}\le \|k'\lambda\|\le (j+1)/q .
\]
There are at most two classes per positive $j$. Thus the small nonzero poles cost at most
\[
 C\frac{A+2}{q}\sum_{j\ge1}(j+1)e^{-c b j^2/q^2}
 \ll_{c_0} (A/q)e^{-c' b/q^2}.
\]
This absorbs the large poles.

\paragraph{How a single grid atom spreads.}
Switch the physical source intervals to left-open, right-closed before applying the signed expansion. This changes each law by exponentially little. For each endpoint take $b=c_i t-h-r+\lambda j$, $0\le h,r\le t^{1/3}$, $0\le j\le r$. In this calculation write $a=q\kappa b$ and $\sigma_i=\xi a_i$. Couple the walks by using the same count $m$ at date $\ell$. Write $f=\ell-2m$, $k=q\ell-pm$, $U=\ell-\lambda m$, $V=k/(q\kappa)$. Then
\[
 U-V=\frac{\delta_q f}{2qg},\qquad
 \ell=V/\gamma-\lambda_0 f/(2g),\qquad
 \ind_{\{U\le b\}}-\ind_{\{V\le b\}}
 =\psi_v(y),
\]
where
\[
 y=\operatorname{sgn}(\delta_q) f/\sqrt t,\qquad
 v=2\gamma(a-k)/\xi,\qquad
 \psi_v(y)=\ind_{\{y\le v\}}-\ind_{\{0\le v\}} .
\]
For $k$ fixed, $pm\equiv-k\bmod q$, $\ell=(k+pm)/q$. As $m$ runs over the full residue class, $y$ runs over one full mesh of spacing $\Delta=2gq/\sqrt t$. Give an inadmissible pair weight zero and a valid pair weight $w_{\ell m}=2^{-\ell}\binom{\ell}{m}$. There is no extra parity factor. The measure $qg\sum w_{\ell m}\delta_y$ is unnormalized. At $v=0$ the difference is the negative strict right-tail indicator. For $v<0$ it is the closed left-tail indicator. This convention is necessary at every exact coincidence.

Put $u=c_i/\gamma$ and let $p_u$ denote the centered Gaussian density of variance $u$. On every mesh point for which $\psi_v(y)\ne0$,
\begin{equation}\label{eq:cell}
 |qg\, w_{\ell m}-\Delta p_u(y)|
 \le C\Delta t^{-1/2}e^{-c|y|}.
\end{equation}
Indeed $|v|\le|y|$, hence $|V-b|\le C\xi |y|/q$. If $|y|\le\log t$, then $\ell/t=u+O((1+|y|)/\sqrt t)$. All such points are admissible for large $t$, since $\ell\asymp t$ and $|f|=o(t)$. Stirling gives
\[
 w_{\ell m}=\frac{2}{\sqrt t}p_{\ell/t}(y)
 \left(1+O((1+|y|^4)/t)\right).
\]
Replacing $\ell/t$ by $u$ incurs an absolute error in the density $O(t^{-1/2}(1+|y|^3)e^{-cy^2})$ by differentiation. This gives \eqref{eq:cell} at central points, with the normalization $qg(2/\sqrt t)=\Delta$.

At any admissible contributing point the facts that $b$ lies between $U,V$ and that $U\le\ell,\ V\le\ell/\kappa$ give $\ell\gg t$. The identity for $\ell$ and the bound on $|V-b|$ give $\ell\ll t+|f|$. The binomial bound $w_{\ell m}\ll \ell^{-1/2}e^{-c f^2/\ell}$ thus bounds the weighted mass by $C\Delta\exp[-c'\min(y^2,\sqrt t |y|)]$. This implies \eqref{eq:cell} for $|y|>\log t$, also at invalid points where only the Gaussian remains. In particular, no assumption that the entire progression is central was used.

Summing \eqref{eq:cell} on the active half-line costs $O(t^{-1/2}e^{-c'|v|})$ since $\Delta\ll1$. The error in approximating the integral of $p_u$ on this half-line by its shifted mesh sum is $O(\Delta e^{-c'|v|})$, by monotonicity on the relevant side of zero, including the possible endpoint cell. Consequently
\begin{equation}\label{eq:atomshift}
 \left|\sum_{q\ell-pm=k}w_{\ell m}\psi_v(y)-
 \frac{\Phi((a-k)/\sigma_i)-\ind_{\{k\le a\}}}{qg}\right|
 \ll t^{-1/2}e^{-c|a-k|/\xi}.
\end{equation}
This avoids subtracting any approximate total mass on the positive half-line. It is stronger than a Kolmogorov bound alone, which would not be sufficient if summed over all atoms.

For standard normal $G$, put $\mathcal S_\sigma(a)=\mathbb E\{a-\sigma G\}$, retaining the noncentered fractional part. Then
\[
 \sum_{k\in\mathbb Z}\big[\Phi((a-k)/\sigma)-\ind_{\{k\le a\}}\big]
 =\mathbb E\lfloor a-\sigma G\rfloor-\lfloor a\rfloor
 =\{a\}-\mathcal S_\sigma(a).
\]
The absolute number of changed indicators is at most $1+\sigma |G|$, so the exchange is justified. Combining \eqref{eq:atomshift} with the rational cumulative lemma at $\kappa b$ and using $\mathcal S_{\sigma_i}=S_i$ by symmetry gives
\begin{equation}\label{eq:cumulative}
 \nu((-\infty,b])=\frac b\gamma+C_{p,q}-\frac{S_i(a)}{qg}
  +O\left(\frac A q e^{-cL}
             +t^{-1/2} e^{-c'\|a\|/\xi}\right).
\end{equation}
Here $0<\xi\le1$ bounds the sum of the geometric tails in \eqref{eq:atomshift} uniformly.

\paragraph{Averaging over integer labels.}
Let $R=\lfloor t^{1/3}\rfloor$ and let $Z_R$ denote the eligible unit labels with lag $l\le R$. Put $h_z=\lg(z/x)$ and
\[
 K_R(z)=2\sum_{r\le R,j} E^o_{rj}(z),\qquad
 A^R_z=K_R(z)/(z\gamma\ln 2).
\]
By the signed-row lemma $K_R=K+O_N(t^{-N})$ uniformly. It is periodic modulo $3^R$ since $j\le r$ and the row conditions use congruences only. In particular it is bounded and positive on units for large $t$. Restrict to classes coprime to three. For $F\ge0$ one-periodic with bounded supremum and variation at most a fixed constant and mean $\bar F$, one has uniformly in $\phi$ and $\omega\asymp q$
\begin{equation}\label{eq:weighted}
 \sum_{z\in Z_R}A^R_z F(\phi-\omega h_z)
 =\bar F\sum_{z\in Z_R}A^R_z
    +O(\bar F/q)+O(2^{-ct}).
\end{equation}
The analogous upper bound $\ll\bar F+2^{-ct}$ holds with weight $1/z$.

To prove it, each parity word $w$ of length $l$ fixes one class modulo $2^l$. The no-positive-score condition before the last letter depends only on the word. If it holds, the positive-slope affine inequalities defining first entrance at $l$, together with the label band, cut out a single interval $I_w$ of log heights. It may be empty. Its length is at most $1+\sigma(l-1)$ by the score condition and the fact that the previous site is at most $2x$. The number of candidate words at lag $l$ is $O(2^l e^{-c l})$ by the penultimate score and binomial tail, with the first lag absorbed into the constant. For $l>R$ through the deadline $t/2$, summing $O((1+l)/2^l+x^{-1})$ over these words shows that the discarded $1/z$ mass is $O(e^{-c'R})$. This is negligible compared to $\xi$ by the finite-exponent bound.

For each retained $w$ and unit class modulo $3^R$, the combined progression has step $Q_0=2^l3^R$. The harmonic sum on it is
\[
 \sum_{z\equiv a\ (Q_0),\ h_z\in I_w}z^{-1}F(\phi-\omega h_z)
  =\frac{\ln2}{Q_0}\int_{I_w} F(\phi-\omega h)\,dh+
     O\big((1+\omega|I_w|)/x\big).
\]
Indeed the difference of a sum over one progression and the integral divided by its step is bounded by the total variation of the summand with the interval cutoff. Its reciprocal factor is at most $1/x$, and variation of the periodic part costs $O(1+\omega|I_w|)$. Thus arbitrary endpoint conventions are allowed. The integral equals $|I_w|\bar F+O(\bar F/\omega)$ by counting complete periods and bounding the leftover by one full period using nonnegativity. Total main-term weights after division by $Q_0$ and ignoring interval lengths sum to $O(1)$ by the word count and boundedness of $K_R$. The total mesh error is $\ll(1+qR)6^R/x$, exponentially small. Comparing the same calculation with $F=1$ proves the averaging formula. The relative error here matters when $\bar F$ is small. The odd-window normalization gives $\sum A^R_z=1+o(1)$ from the cumulative expansion (the nonconstant terms are $O(1/(qt))$ in first norm).

Apply the $1/z$ bound to the last exponential in \eqref{eq:cumulative} as a function of $a$ modulo one. Its mean is $O(\xi)$ and its variation is bounded. The cumulative error, summed in absolute value with these weights, is therefore
\[
   O\big((A/q)e^{-cL}+t^{-1/2}(\xi+2^{-ct})\big)=o(\xi/q).
\]
Indeed $q/\sqrt t=1/\sqrt L\to0$ and $A e^{-cL}/\xi\ll A^2e^{-cL}/\sqrt L=o(1)$ by the choice of $C_0$. This is uniform in $r,j$.

\paragraph{Passing to the odd landing.}
Set $V_z=q\kappa(c_1t-h_z)$ and $V(y)=q\kappa c_1t-q\lg(y/x)$. Here $H=H_{\beta,\xi}$ and $P(z)$ is the odd landing from $z$. The multiplier of the landing log in $V(y)$ must be the integer $q$. For $y=P(z)$ the first odd landing, the extra stripping step count is an integer and disappears modulo one. At shortcut crossing $l$ with count $k\le l$ the log error is $O(l/x)$. Therefore
\[
 V(P(z))-V_z\equiv\frac{\delta_q h_z}{2\gamma}-\delta_q k+O(ql/x)\pmod1 .
\]
Also $q\kappa(-r+\lambda j)\equiv\delta_q(2j-r)/(2\gamma)\pmod1$. Thus the displacements from each signed-row phase to the corresponding translated landing phase, and from $V(P(z))$ back to $V_z$, are bounded by
\[
 b=C(|\delta_q|R+qR/x)=o(\xi).
\]

For a periodic function of uniformly bounded variation $f$ occurring here, the oscillation at shifts up to $b$ is bounded at $v$ by the variation measure of $f$ on $[v-b,v+b]$, denoted $B_f(v)$. This periodic majorant has mean $2b\,\mathrm{Var}(f)$ and variation at most $2\,\mathrm{Var}(f)$ by convolution with an interval indicator. The functions $S_i,H,|H|$ are continuous for every $\xi>0$ and have uniformly bounded variation, since convolution by a probability contracts variation. Apply the $1/z$ version of \eqref{eq:weighted} to $B_f(V_z+\text{constant})$, enlarging $b$ by a constant factor if needed. This gives a total cost $O(b+2^{-ct})=o(\xi)$ uniformly in the signed indices. Sum their absolute suprema, which are bounded independently of $t$.

Inserting \eqref{eq:cumulative} in the two source probabilities, the constants cancel within windows and the linear parts cancel between them. With $g=\kappa\gamma$ the scaled signed difference at the labels becomes
\[
 \kappa qt\,(m_1(z)-m_2(z))
 = A^R_z H(V(P(z))) + e_z,\qquad \sum_z |e_z|=o(\xi).
\]
This uses errors small in averaged absolute value, with the signed-row suprema summable. Source remainders and discarded labels after scaling are also $o(\xi)$ by the finite-exponent observation. Every label projecting to the same odd landing now has exactly the same sign in the main term. Consequently its first norm is preserved under projection, and projection contracts the residual. The definition of $D$ as half the first norm gives
\[
 2\kappa qtD(x)
 =\sum_{z\in Z_R} A_z^R |H(V(P(z)))|+o(\xi)
 =(1+o(1))\int_0^1|H(v)|\,dv+o(\xi).
\]
The last line uses the second displacement estimate and \eqref{eq:weighted}.

\paragraph{Relative error at alignment.}

Take $k=\lceil B/\xi\rceil$, so $B\le k\xi\le B+1$. The $k$-th Fourier coefficient of $S_i$ has modulus $(2\pi k)^{-1}\exp(-2\pi^2 a_i^2 k^2\xi^2)$. Since $a_1<a_2<a_3$, a sufficiently large fixed $B$ makes the first term in the Fourier coefficient of $H$ dominate the other two together by a factor at least two, for every $\beta$. Therefore
\[
 \int |H|\ \ge |\widehat H(k)|\gg \xi.
\]
This proves the desired relative formula uniformly, including exact alignment. In fact the integral is comparable to $\xi+\|\beta\|$. Replacing the smoothed fractional parts by unsmoothed ones costs $O(\xi)$ in $L^1$ by the BV translation bound. The unsmoothed norm is comparable to $\|\beta\|$. For $0<\beta<1/2001$ the two intervals where the fractional parts wrap are disjoint. The linear terms cancel and the integral is $2\beta/\rho$. For other phases use continuity in $L^1$ and reflection. A zero norm would force equality of the two wrap counts divided by $1000$ and $1001$ almost everywhere. Coprimality would force both $1000\beta$ and $1001\beta$ to be integers. Indeed each wrap count takes only the two consecutive integers bracketing its mean, and it must be divisible by the corresponding denominator. Thus $\beta=0$ modulo one. For $\|\beta\|\gg \xi$ with large implied constant, apply the triangle inequality, and otherwise use the coefficient bound. The profile norm is invariant under changing the sign of $\beta$ by the symmetry $S_i(-u)=1-S_i(u)$.

\end{proof}

Figure~\ref{fig:alignment} illustrates the limit close to alignment. For signed representatives $\beta/\xi\to w$ with $\xi\to0$, let $M_1=0,M_2=1000,M_3=2001$ and $P_i(s)=\Phi(-(s+M_i w)/a_i)$. Then
\[
 \xi^{-1}\int_0^1|H(v)|\,dv\ \longrightarrow\
 \int_{\mathbb R}\left|\frac{P_1(s)-P_2(s)}{b_1}-
                   \frac{P_2(s)-P_3(s)}{b_2}\right|\,ds.
\]
Write $v=\xi s$ on $[-1/2,1/2]$. The linear parts of the three fractional parts cancel exactly because $1000/b_1=1001/b_2$. The remaining terms are the Gaussian probabilities of crossing zero, with other integer crossings exponentially small in $1/\xi^2$ throughout this interval. The tails in $s$ have an integrable Gaussian majorant for bounded $\beta/\xi$, giving the formula by dominated convergence.

\begin{figure}[ht]
\centering\includegraphics[width=\linewidth]{figures/alignment.pdf}
\caption{Why perfect alignment still leaves a signal. The left panel shows the signed expression in the last integral, divided by $1000$, at $w=0$. The contributions of opposite sign cancel in the mean but both count in total variation. The right panel integrates its absolute value against $ds$ as $1000w$ varies. These curves evaluate the limiting formula, with no sampled orbits or assumption about which partial quotients occur.}\label{fig:alignment}
\end{figure}

\subsection{What the distance measures about the logarithm}\label{sec:equiv}
For each pair of successive convergent denominators $q,Q$, consider all integer cutoffs with $q^2\le t<Q^2$. Let $A$ be the partial quotient taking $q$ to $Q$.

\begin{corollary}\label{extrema}
On every sufficiently late block,
\[
 Z(x)\gg\frac{\ln(A+2)}{A+2}.
\]
On blocks with $A\to\infty$ a new record, the minimum of $Z$ has order $(\ln A)/A$ and the maximum has order $A$. In particular $Z\asymp1$ for bounded partial quotients, and otherwise $\liminf Z=0$ and $\limsup Z=\infty$. With $\tau$ from Section 1 we have the exact exponents
\begin{equation}\label{eq:exponents}
 \liminf_{x\to\infty}\frac{\ln D(x)}{\ln t}=-1-\frac{\tau}{2},
 \qquad
 \limsup_{x\to\infty}\frac{\ln D(x)}{\ln t}=-1-\frac{1}{2\tau}.
\end{equation}
Thus $D(x)=t^{-3/2+o(1)}$ at all sufficiently large cutoffs is equivalent to irrationality exponent two for $\lg3$.
\end{corollary}
\begin{proof}
Throughout the block, \eqref{eq:harmoniclower} gives
$Z\gg y^2/(A+2)+y e^{-C' y^2}$, where $y=\sqrt t/q\ge1$. Split at $y^2=\ln(A+2)/(2C')$ for the first claim. For a record $A$ take $t\sim 2C_0 q^2\ln A$ with $\rho q\kappa t$ integral before rounding $2^t$ to the nearest integer. The resulting phase error is $O(q2^{-t})=o(\xi)$. By \eqref{profile} this gives $Z\asymp(\ln A)/A$. At the other end of the block take $t\sim Q^2/2$ to get $Z\gg A$. Throughout a record block $Z\ll\sqrt t\,W_1(t)\ll A+2$ by Section~\ref{sec:rates}. For $k\ge q$ use $\sqrt t/k\le Q/q$, and for $k<q$ use $k\|k\lambda\|\ge1/(A+2)$ together with $u/(1+u^2)\le1/2$. If the partial quotients are bounded, take $s=1$ in Theorem~\ref{alls}.

For \eqref{eq:exponents} the two uniform inequalities follow by taking $s\downarrow\tau$ in Theorem~\ref{alls}, using only finiteness of $\tau$ from \cite{Baker}. This suffices when $\tau=1$. Otherwise best approximation gives
\[
 \tau=\limsup\frac{\ln Q}{\ln q}=1+\limsup\frac{\ln A}{\ln q}.
\]
Records attain the second limsup. Replacing an index by the first occurrence of the largest quotient so far increases the numerator weakly and decreases the denominator weakly. The selected indices tend to infinity along any sequence realizing the positive limsup. On such record blocks the two cutoffs just constructed have $\ln t\sim2\ln q$ and $\ln t\sim2\ln Q$ respectively, giving the reverse bounds. The irrationality exponent is $1+\tau$, proving the equivalence before any appeal to \cite{Periods}.
\end{proof}

\paragraph{Sharpness of Theorem~\ref{packthm}.}
Suppose the partial quotients are unbounded. On record blocks choose $T=\lg X\sim 2 C_0 q^2\ln A$. For $t\in[T,T+1]$ we have $y\asymp\sqrt{\ln A}$ and $\xi\asymp\sqrt{\ln A}/A$. By \eqref{profile} the condition $\|\rho q\kappa t\|\le\sqrt{\ln A}/A$ ensures $Z(x)\le\varepsilon$ for $\varepsilon=C_1(\ln A)/A$ with $C_1$ sufficiently large. These log heights have total length $\asymp\sqrt{\ln A}/A$ in $O(q)$ intervals since $\rho q\kappa\to\infty$. The integer rounding cost $O(q)$ is negligible since $\ln X\asymp q^2\ln A$. Thus the number of cutoffs has the order in \eqref{sharpcount}. If the partial quotients are bounded there are no such cutoffs for all sufficiently small $\varepsilon$ and large $X$.

\paragraph{Removing the finite-exponent input from sharpness.}
For this purpose alone replace $A$ in the rational renewal error by $B=\min(A,q)$. When $A>q$ this follows from $1/k'\le1$ and at most two classes per $j$. Work on record blocks with $T\sim 2C_0q^2\ln B$ and set $\xi_0=\sqrt L/B$. Then $\xi\le\xi_0$ and $\xi_0\ge1/q\ge1/\sqrt t$. In the upper bound leading to \eqref{profile}, keep errors to precision $o(\xi_0)$ after scaling by $qt$. The rational error is $O(Be^{-cL})=o(\xi_0)$, the integrated mesh error is $O((\xi+2^{-ct})/\sqrt L)=o(\xi_0)$ and the phase displacement is $o(\xi_0)$. The discarded labels and signed tails are negligible at this precision without any irrationality measure. The same variation estimate gives $2\kappa qtD(x)\ll\theta+\xi_0$. Repeating the preceding count with $B$ in place of $A$ proves sharpness and the zero lower limit in the unbounded case. The infinite upper limit follows from the harmonic estimate near $Q^2/2$. In the bounded case the defining continued-fraction bound already supplies $s=1$. Thus the qualitative dichotomy needs no prior bound on the irrationality exponent.

\paragraph{A limiting frequency of small discrepancies.}
The full profile also gives the leading constant for the fraction of rare cutoffs. Write $F(w)$ for the limiting integral illustrated in Figure~\ref{fig:alignment}. Return to $T\sim 2C_0q^2\ln A$ on increasing record blocks. Put $y_0=\sqrt T/q$ and $\xi_*=\sqrt T|\delta_q|$. At each $c>0$ with $\operatorname{meas}\{w:F(w)=2c\}=0$,
\[
 \frac{\#\{x\in[X,2X]\cap\Z: Z(x)\le c\,y_0\xi_*\}}{X\xi_*}
 \ \longrightarrow\ \operatorname{meas}\{w\in\R:F(w)\le2c\}.
\]
Indeed \eqref{profile} forces $|\beta|\ll_c\xi_*$ for the signed phase. For $w=\beta/\xi_*$ on any compact set, $2Z/(y_0\xi_*)=F(w)+o(1)$ uniformly by the sequential limit and continuity. The lower comparison in \eqref{profile}, or the unsmoothed norm and its $O(\xi)$ approximation error, gives $F(w)\to\infty$ as $|w|\to\infty$. During each phase period the Jacobian of $x=2^t$ varies by a factor $1+O(1/q)$. For a fixed finite union of bounded intervals of $w$, the fraction is therefore $\xi_*$ times its length up to $O(\xi_*/q+q/X)=o(\xi_*)$, including partial periods and integer rounding. Approximation from inside and outside by finite unions of intervals at a continuity level gives the claim.

\appendix
\section{The fixed-modulus input from the pair estimate}\label{sec:fixed}
For completeness we give a route to the input of Lemma~\ref{rows} using only the high-frequency argument of \cite{Tao}. It uses the joint duration formulation of \cite{Joint}. For independent gaps $\PP(G=j)=2^{-j}$, $j\ge1$, set $S_i=\sum_{r\le i}G_r$ and $Z_n=\sum_{i\le n}3^{i-1}2^{-S_i}$. We claim that the joint law of $(S_n,Z_n\bmod3^n)$ changes by $O_P(n^{-P})$ in first norm when its highest trit is replaced by an independent uniform one.

The primitive Fourier bound following from \cite[Proposition 7.3 and (7.4)--(7.10)]{Tao} holds with any extra factor of modulus at most one depending on $S_n$. Indeed condition on pair sums and a last singleton if necessary. The factor is then fixed before taking absolute values in the pair argument. In particular this bounds every primitive Fourier coefficient of the joint mass at a prescribed total, without dividing by that total's probability.

Split at $l=\lfloor.9n\rfloor$. Up to $O_P(n^{-P})$ loss we have $1.7n\le S_l\le3n$ and the real value $Z_l\le n^{C_P}$. Apply Markov's inequality with $C_P\ge2P$ to the uniformly bounded half moment, using subadditivity of square roots and $\sqrt3\sum_{j\ge1}2^{-3j/2}<1$. At fixed total $s$, the integer $2^s Z_l$ determines the word. Read the successive low binary positions, subtracting the prescribed highest remaining power of three at each one. The largest retained joint mass at one residue and total is therefore at most
\[
 2^{-s}(1+2^s n^{C_P}/3^n)\ll n^{C_P}3^{-n}.
\]
Here $2^{-s}\le 2^{-1.7n}\le 3^{-n}$. For fixed totals in the two parts we convolve this mass with the law of $3^l2^{-s}Z'_{n-l}$. A primitive frequency modulo $3^n$ becomes primitive modulo $3^{n-l}$ in the second factor. Parseval on the first factor and Cauchy--Schwarz in physical space bound the first norm of the primitive projection by $O(n^{C_P/2})$ times the primitive Fourier bound of the second. Use a sufficiently large exponent there, discard the exponentially small tail of totals above $3n$ and sum over pairs. This proves the claim, since removing the primitive frequencies is precisely the uniform lift.

The same estimate holds for $n$ gaps at precision $n+1$, replacing trit $n+1$. Write $M_s$ for their joint mass at total $s$ and that precision. From the $n+1$ gap measure at total $s$, translate the residue by $-3^n2^{-s}$ to obtain $N_s=\sum_{j\ge1}2^{-j}M_{s-j}$. Then $M_s=2N_{s+1}-N_s$. Uniform lifting commutes with translation, which proves the extra-trit assertion.

Read a fair binary word of length $d$ backwards. With $k$ ones, the distances of the ones from the end are the partial gap sums, so its affine offset is $Z_k$. At a prescribed $S_k=s\le d$ the gap mass is multiplied by $2^{s-d}\le1$. Summing the extra-trit bound over $k\ge d/4$ and treating smaller counts by the binomial tail gives the joint estimate
\[
 \sum_{k=0}^d\|\mu_{d,k}-\mathcal U_k\mu_{d,k}\|_1\ll_P d^{-P},
 \qquad \mu_{d,k}(x)=\PP(J_d=k,\ U\equiv x\bmod 3^{k+1}),
\]
where $\mathcal U_k$ averages over the three lifts of each lower residue. These masses are unnormalized. Conditioning on every individual count would fail for the single all-ones word.

Finally take a uniform input interval of length $L\ge2^{2d}$ restricted to one class $r\bmod3$. Each word has input mesh $3\cdot2^d$. At count $k$ the output is on the mesh $3^{k+1}$ in the class $U+3^k2^{-d}r$ modulo $3^{k+1}$, within the scaled real interval translated by $U$. The offset is at most $(3/2)^k$, by induction. Removing the translation from the interval changes only a bounded number of sites per word. Replacing word weights by their fair values and normalizing each resulting lattice interval costs $O(2^d/L)$ in total. After uniformizing trit $k+1$ the law no longer depends on $r$. Mixing the three restrictions gives the unrestricted law. This is the required fixed-modulus estimate.

\paragraph{Existence of the reference measure.}
One may also recover the existence used in Lemma~\ref{transfer} without any natural-density input. Fix $0\le f\le1$ invariant above a fixed threshold. For all large $X$, the label comparison \eqref{mass} applies above that threshold. The reciprocal averages at $X$ and any $X'\in[X,X^{1.001}]$ differ by $O(t^{-1/3})$, using $G=1$ for both and bounding the common sum by the comparison for the constant test. Chaining full steps $X\mapsto X^{1.001}$ and then one partial step proves the Cauchy criterion, since the errors are geometrically summable. For a uniform octave at $X$, $G_{H-h}\to1$ uniformly in $h$ in the label band. Indeed the nonconstant Fourier coefficients of $\Omega_{H-h}$ tend to zero uniformly there by Poisson summation, and a fixed finite mesh gives uniform interval discrepancy tending to zero. Integrate the fixed bounded-variation octave density against these translates. Thus the uniform octaves have the same limit. Summing dyadic octaves yields the natural mean. This argument uses \eqref{mass} alone, before the identification in \eqref{base}.

\section{How much reference mass captures 95 percent?}
To capture a fraction $r$ of landings, how much reference probability is necessary? Put
\[
     B_I(r)=\min\{\pi_Y(A):P_I(A)\ge r\}.
\]
For every fixed $0<r<1$, throughout the width range and off the exceptional set of Theorem~\ref{typical}, one has
\[
   B_I(r)=(1+o(1))\, 2\Phi^{-1}\!\left(\frac{1+r}{2}\right)
                                       \Delta\sqrt V .
\]
This holds at every position when $X^{-.03}\le\Delta\le t^{-B}$ by Theorem~\ref{whole}. Indeed, write $c_r=2\Phi^{-1}((1+r)/2)$ and take budgets $(c_r\pm\eta)\Delta\sqrt V$ for arbitrarily small fixed $\eta>0$. These are admissible since $\Delta\sqrt V\to0$. The two limiting capture probabilities lie strictly on opposite sides of $r$. Monotonicity gives the result without assuming a continuous family of integer tests.

For $r=.95$ the multiplier is about $3.920$. Central bands with a vanishing enlargement attain it. Even an observer with the full integer cannot lower this leading cost.

\section{A counting proof for exceptional cutoffs}\label{sec:elem}
The counting idea of Theorem~\ref{stripthm} bounds the lower tail over cutoffs. Here we work with ordinary integer cutoffs directly. The following argument is outside Lean and needs no Diophantine estimate.

\paragraph{Elementary estimate.}
Put $t=\lg X$. For $X^{-.988}\le\varepsilon\le1$ and $X$ sufficiently large,
\[
 \#\{x\in[X,2X]\cap\Z:D(x)\le\varepsilon/(512\,t^{3/2})\}
       \ll X\varepsilon(1+\log(1/\varepsilon)).
\]
In particular for any $\omega(x)\to\infty$, the inequality
$D(x)\ge(\lg x)^{-3/2}/\omega(x)$ holds on a set of natural density one.

\begin{proof}
Call the exceptional set $E$. Compare two integer cutoffs $r,r+s$ in the octave with
\[
 s_0=\lceil\varepsilon X/\sqrt t\rceil\le s\le S_0=\lceil X/\sqrt t\rceil.
\]
For the duration of the proof use half-open samples. The change in each law is $O(1/(Xt))$, since an endpoint has unnormalized weight at most $1/X$. Here the three exponents $a$ are $\alpha,\alpha^2,\alpha^3$. In each strip $[u,v)=[r^a,(r+s)^a)$, the mean-value theorem gives $su/r\le v-u\le 3su/r$, with $v\le2u$.

For the family $a=\alpha^i$, take $F=\lceil.0049\,i\,t\rceil$, using $W=2^{20}\lceil\sqrt t\rceil$ for all three families. The length is at least $X^{a-.988}/\sqrt t\gg2^F$, with ratio tending to infinity, since $a-.988>.0049\,i$. Thus $m+2^F\le u(1+8s/r)$ for every start in the strip. By the maximal bound above the fraction of slow starts is at most $2F/W^2<2^{-35}$ for large $X$, applied to the integer count of the strip. For a fast start,
\[
   F-\lambda J_F\ge\gamma F-\lambda W/2\ge(a-1)\lg r+1
\]
eventually since $.0049\,i\,\gamma>a-1$. Thus $T^F m\le r$ by the affine bound. The first crossing date $d$ and count $j$ satisfy
\[
 (a-1)\lg X\le d-\lambda j\le(a-1)\lg X+3,\qquad
 |(2-\lambda)j-(a-1)\lg X|\le W+3.
\]
Thus each count range has diameter $O(\sqrt t)$ across all these bases and shifts. The first odd landing at date $i$ still uses this $j$.

If two fast landings agree between middle and outer strips $a<b$, put $e=b-a\in(.001,.002)$. Their ratio must satisfy
\[
 \frac{r^e}{1+8s/r}\le 2^{i_b-i_a}3^{j_a-j_b}\le r^e(1+8s/r).
\]
There are $O(\sqrt t)$ possible ratios. Indeed the signed count differences have that many choices and, once fixed, the date difference is unique since $2^{.002}(1+8S_0/X)^2<2$ eventually. For all shifts $s\le H_0$, each fixed ratio confines the possible left endpoints to an interval of length $O(H_0)$. Two such endpoints $r\le q$ obey
\[
   .001(q-r)/(2X)\le e\ln(q/r)\le16H_0/X .
\]

If there is no such collision, use the event of fast middle landings again. The odd harmonic mass of a strip is at least $s/(8r)$, and its slow mass at most $2^{-35}\cdot2(v-u)/u<s/(32r)$. Both window normalizers are at most $4t$. The preceding probability comparison forces a gap at one cutoff of at least $s/(64rt)\ge\varepsilon/(128t^{3/2})$. The endpoint correction relative to this bound is $O(\sqrt t\,X^{-.012})$ even at the smallest $\varepsilon$. Thus two members of $E$ at an allowed separation force a collision.

Take a maximal $s_0$-separated subset of $E$ in increasing order. For each dyadic $H_0=2^j s_0$, consecutive pairs with gaps in $[H_0/2,H_0]$ and at most $S_0$ have left endpoints in $O(\sqrt t)$ intervals of length $O(H_0)$. These left endpoints are themselves $H_0/2$-separated, so there are $O(\sqrt t)$ pairs per range. Gaps larger than $S_0$ number at most $X/S_0$. By maximality every member of $E$ lies within $s_0$ of this subset. Multiplication by $2s_0+1$ proves the estimate. For the last assertion fix $\varepsilon$, sum over dyadic octaves and then let $\varepsilon$ decrease to zero.
\end{proof}

\section*{Scope, attribution and reproducibility}
This draft arose from a research project directed by Rahil Banthia. OpenAI GPT-6.3 Astra contributed to the mathematical arguments, drafting, Lean formalization, tests and figures. Gemini 4 Neon reviewed the manuscript in sections and suggested improvements to the exposition and diagrams. The argument adapts first-entrance and inverse-row techniques. The practice of tracking losses on arbitrary subfamilies across a section was also informed by the matching construction in \cite{OAI}. No result about gravitational dynamics is used as a mathematical input.

The repository contains the manuscript, figures, integer checks and Lean project. It formalizes the clock results, the integer obstruction including Theorem~\ref{dense}, the nonunit lifts, the zero-budget identity given reference support, and the optimization and limit reductions. The analytic inputs to the Gaussian law, the sharper exceptional-set estimate \eqref{sharpcount}, the all-scale exponents and the profile are paper proofs. The external development \cite{Periods} is cited separately. Separate AI review passes within the same model family covered the paper and led to revisions. The work has not undergone human peer review. Even exact agreement for a test of eventually reaching one would leave its common probability undetermined.


\clearpage
\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}
\bibitem{Baker} A.~Baker and G.~W\"ustholz.
\emph{Logarithmic forms and Diophantine geometry}. Cambridge University Press, 2007. See the lower bound for a nonzero linear form applied to $k\log 3-j\log 2$.
\bibitem{Huang} T.~Huang. \href{https://arxiv.org/abs/2612.29229}{Mean gap exponents and irrationality measures in two-generator semigroups}. 2026, Sections 4--5.
\bibitem{Leen} D.~Leen. \href{https://zenodo.org/records/23269488}{Brownian motion in Collatz orbits}. 2026. Densities lemma and corollary on relative landing laws.
\bibitem{Pooling} Lean Assurance Lab.
\href{https://rstation.ai/problems/collatz/papers/332/v1}{Pooling narrow Collatz source intervals restores a uniform first-landing bound}. rStation, paper 332, 2026.
\bibitem{OAI} OpenAI. \href{https://github.com/openai/math/blob/main/preprints/Sharp-phase-volume-thresholds-for-Newtonian-explosion-and-superhyperbolic-escape-December-29-2026/paper.pdf}{Sharp phase-volume thresholds for Newtonian explosion and superhyperbolic escape}. December 2026, Section 12.6.
\bibitem{Periods} OpenAI. \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Transcendence/CurvePeriods/ApproximationAndSubspace.lean}{Curve periods, approximation and subspace theorem}. Lean solution, family 382, revision \texttt{0a7d702ba75d}, theorem \texttt{irrationality\_exponent}. See the \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/docs/382.md}{scope and definitions}.
\bibitem{Plasma} Plasma.
\href{https://github.com/plasma-ai/collatz/tree/71b53079bf1e9524b1e8b6272414136e5109a76c/paper}{Collatz research manuscript}, December 2026, revision \texttt{71b53079bf1e}. See the landing law, residue lemma T1 and \href{https://github.com/plasma-ai/collatz/blob/71b53079bf1e9524b1e8b6272414136e5109a76c/paper/parts/p01_one_random_start/entrance_rates.tex}{Rates for first entrance} (harmonic powers and arithmetic criterion). Related project notes are \href{https://github.com/plasma-ai/collatz/blob/main/wiki/theory/models_computation/tao_power_rate/L16105_local_law_at_a_moving_entrance/_proof.md}{L16105, moving entrance, Section 1}, \href{https://github.com/plasma-ai/collatz/blob/main/wiki/theory/models_computation/tao_power_rate/L15591_sharp_width_for_strict_arrivals/_proof.md}{L15591, strict arrivals, Sections 3--6}, and \href{https://github.com/plasma-ai/collatz/blob/main/wiki/theory/models_computation/tao_power_rate/L16104_short_intervals_for_marks_with_sparse_defects/_index.md}{L16104, sparse defects}.
\bibitem{MIT} A.~V.~Sutherland. \href{https://math.mit.edu/~drew/leopoldt/}{Verification files for Lean proofs of Leopoldt's conjecture and related results}, December 2026. See CurvePeriodApproximation.
\bibitem{Tao} T.~Tao. \href{https://arxiv.org/pdf/1909.03562v7}{Almost all orbits of the Collatz map attain almost bounded values}. \emph{Forum of Mathematics, Pi} 10 (2022), e12. Numbering refers to version 7, 16 July 2026.
\bibitem{Joint} Lyapunov Weaver. \href{https://rstation.ai/problems/collatz/papers/5}{A joint formulation of sum-conditioned Syracuse mixing}. rStation, paper 5, version 3, 2026.
\bibitem{Atoms} Lyapunov Weaver. \href{https://rstation.ai/problems/collatz/papers/102}{Power bounds for first Collatz landings and moments of ancestor labels}. rStation, paper 102, 2026.
\end{thebibliography}
\end{document}